\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}

\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = ahm-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = ahm-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = ahm-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = ahm-palatino-sc, load = ahm-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{xltabular}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,calc,positioning,fit,cd,backgrounds,decorations.pathreplacing}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage{bm}
\def\AHMtitle{Beyond Grothendieck I}
\def\AHMsubtitle{The generation of mathematical language: from structure to generativity}
\def\AHMshorttitle{Beyond Grothendieck I}
\def\AHMauthor{Vincent Liu}
\def\AHMaffiliation{WiseMotif.ai}
\def\AHMaffiliationurl{https://wisemotif.ai}
\def\AHMemail{vincent.liu@wisemotif.ai}
\def\AHMorcid{https://orcid.org/0009-0000-8718-222X}
\def\AHMversion{Preprint \textperiodcentered\ 1.0.0}
\def\AHMdate{December 2026}
\def\AHMdoi{}
\def\AHMlicence{CC BY 4.0}
\def\AHMmsc{06A15, 03G10 (primary), 18A40, 68V15 (secondary)}
\def\AHMkeywords{conservative extensions, implicational theories, closure operators, meet-irreducible models, generative invariants, mathematical discovery}
\hypersetup{pdftitle={Beyond Grothendieck I. The generation of mathematical language: from structure to generativity}, pdfauthor={Vincent Liu}, pdfsubject={A research paper of the GAI-MUA programme}, pdfkeywords={conservative extensions, implicational theories, closure operators, meet-irreducible models, generative invariants, mathematical discovery}}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{ahmteal}{HTML}{0B5F63}      
\definecolor{ahmrule}{HTML}{A7C2C5}
\definecolor{ahmgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=ahmteal,citecolor=ahmteal,urlcolor=ahmteal,filecolor=ahmteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{ahmfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{ahmpart}{\fancyhf{}}

\makeatletter
\newcommand{\AHMmaketitle}[1]{%
  \thispagestyle{ahmfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{ahmgrey}\AHMversion\enspace\textperiodcentered\enspace\AHMdate\hfill
   \ifx\AHMdoi\@empty\else\href{https://doi.org/\AHMdoi}{doi:\AHMdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\AHMlicence}\par}%
  \vspace{1.4mm}{\color{ahmrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\AHMtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\AHMsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\AHMauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\AHMaffiliationurl}{\AHMaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\AHMemail}{\AHMemail}\enspace\textperiodcentered\enspace\url{\AHMorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\AHMmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\AHMkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{ahmpart}

\def\@secnumfont{\bfseries}
\def\ahm@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\ahm@needspace{14\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\ahm@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\AHMkeep}[1]{\ahm@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\def\@pnumwidth{1.9em}
\newdimen\ahm@tocgap \ahm@tocgap=1.5em
\newcommand{\ahmtocpart}[2]{\hb@xt@4.6em{Part~#1.\hfil}#2}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\addvspace{.9em\@plus.2em}%
  \begingroup\parindent\z@\leftskip4.6em\rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap
  \parfillskip-\rightskip\hyphenpenalty\@M
  \leavevmode\hskip-4.6em{\scshape #1}\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak
  \hb@xt@\@pnumwidth{\hfil#2}\par\endgroup\nobreak\vskip.15em}
\def\@tocline#1#2#3#4#5#6#7{\ifnum#1>\c@tocdepth\else
  \par\addpenalty\@secpenalty\addvspace{#2}%
  \begingroup\hyphenpenalty\@M\@tempdima#4\relax
  \parindent\z@\leftskip#3\relax\advance\leftskip\@tempdima
  \rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap\parfillskip-\rightskip
  #5\leavevmode#6\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak\hb@xt@\@pnumwidth{\hfil\normalfont#7}\par
  \endgroup\fi}
\def\l@section{\@tocline{1}{.3em\@plus.1em}{\z@}{2.1em}{}}
\def\l@subsection{\@tocline{2}{\z@}{2.1em}{3.1em}{}}
\def\l@subsubsection{\@tocline{3}{\z@}{5.2em}{\z@}{}}
\def\ahm@tocentry#1#2#3{\@ifempty{#2}{\hskip-\leftskip}{\@ifempty{#1}%
  {\hskip-\@tempdima\hb@xt@\@tempdima{#2.\hfil}}%
  {\hskip-\@tempdima\hb@xt@6.2em{#1~#2.\hfil}}}#3}
\def\tocsection{\ahm@tocentry}
\def\tocsubsection{\ahm@tocentry}
\def\tocsubsubsection{\ahm@tocentry}
\def\tocappendix{\ahm@tocentry}

\newtheoremstyle{ahmplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\AHMsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{ahmplain}
\newtheorem{theorem}{Theorem}[section]
\AHMsharedthm{proposition}{Proposition}
\AHMsharedthm{lemma}{Lemma}
\AHMsharedthm{corollary}{Corollary}
\AHMsharedthm{conjecture}{Conjecture}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{ahmdefinition}
\AHMsharedthm{definition}{Definition}
\AHMsharedthm{hypothesis}{Hypothesis}
\AHMsharedthm{construction}{Construction}
\AHMsharedthm{problem}{Problem}
\theoremstyle{ahmremark}
\AHMsharedthm{remark}{Remark}
\AHMsharedthm{notation}{Notation}
\AHMsharedthm{example}{Example}
\AHMsharedthm{observation}{Observation}

\newwrite\ahm@lnk
\AtBeginDocument{\immediate\openout\ahm@lnk=\jobname.lnk\relax}
\def\ahm@laststmt{}\def\ahm@lastkind{}
\newcommand{\ahm@track}[2]{\AddToHook{env/#1/end}{\xdef\ahm@laststmt{\@currentlabel}\gdef\ahm@lastkind{#2}}}
\ahm@track{theorem}{Theorem}\ahm@track{proposition}{Proposition}\ahm@track{lemma}{Lemma}
\ahm@track{corollary}{Corollary}\ahm@track{mainthm}{Theorem}\ahm@track{definition}{Definition}
\ahm@track{hypothesis}{Hypothesis}\ahm@track{construction}{Construction}\ahm@track{remark}{Remark}
\ahm@track{conjecture}{Conjecture}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \protected@write\ahm@lnk{}{\string\AHMleanrow{\ahm@lastkind}{\ahm@laststmt}{\thepage}{\detokenize{#2}}}%
  \else
    \protected@write\ahm@lnk{}{\string\AHMleanrowref{#1}{\thepage}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newtoks\ahm@rows
\newread\ahm@in

\newcommand{\AHMleansummary}{\IfFileExists{generated/lean-summary.tex}{%
  \global\ahm@rows{}%
  \openin\ahm@in=generated/lean-summary.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\ahm@in
    \read\ahm@in to\ahm@line
    \ifx\ahm@line\@empty\else\global\ahm@rows\expandafter{\the\expandafter\ahm@rows\ahm@line}\fi
  \repeat
  \endgroup\closein\ahm@in
  \begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.27\textwidth} r r r >{\raggedright\arraybackslash}p{.36\textwidth}@{}}\toprule
  \S & Section & Page & Stat. & Decl. & Lean modules\\\midrule\endhead
  \the\ahm@rows\bottomrule\end{longtable}}{}}

\makeatother

\definecolor{ink}{HTML}{22384A}
\definecolor{lake}{HTML}{2E8794}
\definecolor{rust}{HTML}{C06C58}
\colorlet{ahlake}{lake}
\colorlet{ahrust}{rust}

\allowdisplaybreaks[2]

\newcommand{\Pow}{\mathcal P}
\newcommand{\F}{\mathcal F}

\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}

\newcommand{\U}{\mathcal U}

\newcommand{\E}{\mathcal E}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Cx}{\mathbb C}
\newcommand{\id}{\mathrm{id}}

\newcommand{\Fix}{\operatorname{Fix}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}

\newcommand{\Mod}{\operatorname{Mod}}

\newcommand{\res}{\operatorname{res}}

\newcommand{\rad}{\operatorname{rad}}

\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\dd}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\blank}{\varnothing}

\newcommand{\imp}{\Rightarrow}
\newcommand{\xto}[1]{\xrightarrow{\,#1\,}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\key}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\tikzset{every picture/.style={line width=.55pt,draw=black!80,font=\footnotesize,
    >={Stealth[length=3.4pt,width=2.7pt]}},
 box/.style={draw=black!80,rounded corners=2pt,line width=.55pt,inner sep=3pt,align=center,font=\footnotesize,fill=black!2},
 test/.style={box,draw=ahlake,fill=ahlake!6,line width=.6pt},warn/.style={box,draw=ahrust,fill=ahrust!5,line width=.6pt},
 go/.style={->,line width=.55pt,draw=black!80},
 back/.style={go,dashed,draw=ahrust},point/.style={circle,draw=black!80,line width=.55pt,fill=white,inner sep=2.2pt,minimum size=14pt,font=\footnotesize},
 note/.style={font=\scriptsize,align=center,fill=white,inner sep=1.4pt,draw=none,rounded corners=1pt}}

\newcommand{\reading}[2]{\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm]#2\end{tikzpicture}\caption{#1}\end{figure}}

\newcommand{\references}{\begingroup\bibliographystyle{aomplain}\bibliography{src/library}\endgroup}

\begin{document}
\AHMmaketitle{%
Grothendieck's structural method changed the space in which a mathematical problem is posed, while leaving unasked how the language of the problem is itself acquired. We isolate the first half of that question for finite implicational theories. Knowing the consequences of every old premise need not determine the consequences of a newly introduced predicate. Let $P$ be the ordered set of proper meet-irreducible models of the original theory and $H$ a finite set of new predicates. The maximal conservative extensions correspond bijectively to increasing maps $P\to\Pow(H)$. Every conservative extension admits a canonical maximal strengthening, and a necessary and sufficient condition determines when this strengthening leaves the full set of consequences of each old premise unchanged. We then ask which predicates a language must acquire before every further maximal addition can be defined by conjunction. A minimal solution names precisely those complements of principal ideals in $P$ that no old conjunction defines. Thus at most $|P|$ new predicates suffice, and the supports in a minimal solution are unique up to permutation, even when exponentially many supports are missing.
}
\tableofcontents
\section{Introduction}\label{s:intro}
\subsection{From structural unity to generative unity}
\pdfbookmark[1]{Introduction: from structural unity to generative unity}{introgenesis}

Grothendieck's mathematics is recognised less by any single theorem than by the place in which it taught a problem to live. His own account of the method, in the \emph{Esquisse d'un programme} and in \emph{R\'ecoltes et Semailles}, is explicit: one does not attack a question head on, one enlarges the ambient space until the question becomes the visible trace of a structure \cite{sketch,bio}. A scheme is a space assembled from rings and recovered from the rings that map into it. A topos is a category of sheaves that carries its own internal logic. A stack records objects together with their automorphisms over a base, so that the base and the descent by which an object is glued belong to the object itself \cite{ega,stacks}. In each case an object is determined by the maps that reach it, and an invariant is a construction that respects those maps. Unity is achieved not by proving one large theorem but by providing one language in which many theorems become instances.

Two features of this method are worth separating. The first is the primacy of the ambient structure: the mathematical work consists in enlarging the background until the obstruction appears as a relation between objects rather than as a defect of a calculation. The second is functoriality: the quantities that survive the enlargement are precisely those that transform with the maps. Both features have a silent condition. They presuppose that the language in which the ambient structure is described has already been fixed, and that the mathematician who chooses it stands outside the object of study. For the structural programme the condition is harmless; it is even its possibility. For a question about the production of mathematical language it is exactly the point at issue.

This introduction explains how the three parts of this work proceed from that observation. It states which philosophical questions are being asked, which mathematical objects answer them, and where the answers stop.

\subsubsection{Three questions left open by structural unity}

The structural method classifies structures once a vocabulary is available. It does not ask by what right a new primitive enters a language, when an extension of a language adds nothing to what could already be said, or what a language must name before every later definition can be built from names it already has. These are questions about the passage from one vocabulary to a larger one. Part~I makes them exact in a finite setting. The observations available in the old language are fixed, and a new predicate is adjoined. The models that remain after any consistent record of observations form an ordered set, the possible extensions of the theory are increasing maps from that order, and the predicates a language must acquire form a canonical subset of a finite lattice. The first philosophical claim of this work is that the acquisition of a concept can be separated into its conditions of introduction and its consequences for use, and that the separation is not a figure of speech but a theorem with a counterexample. Knowing the consequences of every old premise, in the example with which Part~I opens, does not determine what follows from the new concept itself.

The structural method also describes what can be said, not what it costs to find out. A functor of points recovers an object from its maps; it does not price the experiments by which an investigator discovers which map is present. Once the investigation itself is placed in the theory, the choice of the next experiment, the decision to stop and the decision to forget become mathematical objects. Part~II gives the investigator a budget and an order of admissible questions. It proves that the order of the remaining possibilities determines the optimal worst-case cost exactly, that certifying a proposed answer and identifying it can differ by a factor growing with every independent component, and that removing a maximality assumption can turn a linear cost into an exponential one. The second claim is that the responsibility of an investigator can be stated as a theorem rather than a norm: a proposed experiment, a stopping rule or a memory partition is either supported by an optimality argument or refuted by an explicit witness.

The third question concerns the vocabulary in which several investigations are compared. Structural unity places its objects inside one topos; the comparison of theories is then a construction internal to a common language. When observers hold only fragments of a language, and the fragments grow, the comparison is no longer given. Part~III removes that premise. Each observer retains the interpretations consistent with its own reports, and a common world must be built from the comparisons actually available. It proves that local agreement can fail to produce a single assignment, that there may be no least refinement of a set of observations which restores exactness, and that the assertions shared by all admissible designs are exactly the intersections of the prescribed sets together with the singletons that the designs can individually distinguish. The third claim is that the possibility of a common world is itself a mathematical condition, one which may fail, and whose failure and repair can be measured.

\subsubsection{From programme to theorem}

These questions have been asked before, most often in philosophical form. The programme of generative mathematics proposes that mathematical objects, the relations among them, the structures they form and the rules that produce structures be treated as data of a single mathematical theory. Stated only at that level the proposal is not yet mathematics, and it would be a mistake to present it as a result. What converts a programme into mathematics is a supply of objects, operations, invariants and theorems in which a philosophical word is replaced by a precise mathematical object.

The objects of this work are finite: closure systems and their model families; the residual orders and up-set lattices of consistent records; safety games played on changing state spaces; finite categories and their presheaves. The operations are conservative extension, canonical strengthening, intervention at a new premise, challenge and update, and change of vocabulary. The invariants are the order $P$ of proper meet-irreducibles of a model family, the optimal worst-case depth $d(R)$ of a residual order, the defect $C\Phi C-\Phi C$ of a reconstruction operator, the minimum number of auxiliary coordinates needed to represent a constraint, and the class of probes closed under retracts. The theorems are the classification of extremal conservative extensions and the uniqueness of minimal language extensions in Part~I, the exact cost recursions and the characterisation of memory in Part~II, and the characterisation of shared assertion and the bounds on auxiliary coordinates in Part~III.

Nothing in these statements depends on a philosophical vocabulary, and no philosophical sentence in this trilogy is asserted more strongly than the corresponding theorem permits. Where a question is left open, it is recorded as a conjecture with its own status: two mathematical conjectures close Part~III, and a further claim about conceivable future mathematics is stated as a philosophical conjecture, used in no proof and in no formal declaration. The distinction is kept in the wording throughout.

\reading{The three questions and the objects that answer them. Each part enlarges what is admitted into the theory: first the vocabulary, then the investigator, then the common language of comparison.}{
\node[box,text width=3.3cm,minimum height=1.25cm](a) at (0,4.4){Part I\\a language $L$\\extends to $L\sqcup H$};
\node[test,text width=3.3cm,minimum height=1.25cm](b) at (6.4,4.4){increasing maps\\$P\to\Pow(H)$\\minimal name sets};
\node[box,text width=3.3cm,minimum height=1.25cm](c) at (0,2.2){Part II\\an investigator\\queries the remnant $R$};
\node[test,text width=3.3cm,minimum height=1.25cm](d) at (6.4,2.2){exact depth $d(R)$\\certificates, memory};
\node[box,text width=3.3cm,minimum height=1.25cm](e) at (0,0){Part III\\observers with\\changing vocabularies};
\node[test,text width=3.3cm,minimum height=1.25cm](f) at (6.4,0){$C\Phi C=\Phi C$\\shared assertions};
\foreach \x/\y in {a/b,c/d,e/f}{\draw[go](\x)--node[note,above]{generates}(\y);}
\draw[back](a)--node[note,left]{prices}(c);
\draw[back](c)--node[note,left]{compares}(e);
}

\subsubsection{What is inherited and what changes}

The inheritance from Grothendieck's programme is acknowledged at each point. Part~I uses the relative point of view: an extension is studied over the old theory precisely as a scheme is studied over a base, and the fibre over a fixed observable theory is the object of classification. Part~II treats the possible theories of a fixed base as a space with an order, and the cost of a question as a function on that space. Part~III uses sites and sheaves as its model of local data and gluing, and asks what a sheaf-theoretic comparison presupposes when the topology of the observations itself is allowed to change \cite{stacks}. What changes is the direction of the question. In the structural setting the ambient category is fixed and the objects vary inside it; here the ambient language is one of the things that varies, and the price of varying it is part of the theorem rather than a preliminary to it.

This is not a rival to schemes or to toposes, and nothing below is a foundation for either. The finite models are chosen because they permit exact statements. In a theory with undecidable consequence the failure to identify a rule could always be attributed to the cost of reasoning; in the examples studied here an observer who knows every consequence of every old premise can still fail, so the obstruction belongs to the choice of observations and not to the limits of calculation.

\subsubsection{Evidence and the order of reading}

The mathematical results of the three parts are proved in full. A subset of them has also been checked by a proof assistant; the formalised statements and the correspondence with the text are recorded in an appendix, and the text does not present a result as formalised unless that correspondence is complete. The finite enumerations are accompanied by the scripts that produce them, and each numerical statement in the text is reproducible from the files distributed with the work. The philosophical claims are conditional on the theorems cited for them.

Part~I is self-contained and may be read with its summary of the argument, which follows this introduction. Part~II takes from Part~I the classification of extremal extensions and the order $P$; the results it uses are recalled where they are first needed. Part~III takes from both parts only the question they leave open, and recalls the notation it borrows. A reader interested in the general position may read this introduction, the summaries at the beginning of each part, and the conclusions; a reader interested in the proofs will find each part organised so that the definitions precede the theorems that use them.

\subsection{Summary of the argument}

Two mathematicians agree on every implication in their common language. One of them introduces a new predicate. The other learns, for every possible collection of old hypotheses, whether the new predicate follows. How much of the enlarged mathematics has been communicated?

Here is a first answer. Let the old language have two letters $a,b$, with no nontrivial implications. Give a third letter $h$ the two rules
\begin{equation}\label{intro:pair}
 a\imp h,\qquad h\imp a.
\end{equation}
Now erase the second rule. Every experiment just described has the same outcome as before. Even a record of the complete enlarged conclusion of each experiment would be identical. What has disappeared is the possibility of \emph{starting} with $h$ and recovering $a$. To detect the loss, the second mathematician must be allowed to ask a question in the new language.

This asymmetry has consequences for the philosophy of concept formation. A concept has conditions of introduction and consequences of use. An account of its origin may specify the former with arbitrary precision while leaving the latter undetermined. A machine trained on the traces of successful derivations encounters precisely this difficulty when asked to design a new theory. The missing evidence can concern a use of a word which no previous problem required.

We study a finite version in which the missing evidence can be located exactly. The choice of scale is deliberate. In a theory with undecidable consequence, failure to identify the rules might be attributed to the cost of reasoning. In our examples even an observer who knows every consequence of every old premise can fail. This leaves a mathematical question about the choice of observations after all limitations on calculation have been removed.

\subsubsection{A classification and an obstruction}
Let $V$ be a finite set. A theory in our principal model is a family $\F$ of subsets of $V$, containing $V$ and closed under intersections. Think of the members of $\F$ as the possible complete inventories of true atomic assertions. For $X\subseteq V$ write
\[
 c(X)=\bigcap_{F\in\F,\ X\subseteq F} F.
\]
Enlarge $V$ by a disjoint finite set $H$. A family $\E$ of the same kind on $V\sqcup H$ is conservative if its projections onto $V$ are exactly $\F$. Stronger theories have fewer models. Call a conservative theory \emph{extremal} if no proper strengthening is conservative.

Let $P$ consist of the proper members of $\F$ which are not intersections of two strictly larger members. Give $P$ the inclusion order. The following classification is proved in Section~\ref{s:geometry}. Section~\ref{s:dynamics} shows how the labels compose.
\begin{theorem}[Classification, in brief]\label{intro:th}
The extremal conservative extensions correspond bijectively to increasing maps
\[
                \lambda:P\longrightarrow\Pow(H).
\]
The models of the extension are precisely the intersections, including the empty intersection, of the sets $p\cup\lambda(p)$. The collection of its full answers on all old inputs determines $\lambda$. If $j(P)$ is the number of order ideals of $P$, there are $j(P)^{|H|}$ such extensions.
\end{theorem}

In particular the size of the problem need not be governed by the number of old models. A chain and an antichain of the same cardinality give very different numbers of possible theories. The difference affects what an investigator should ask first. In Part II the order becomes the domain of an adaptive decision problem.

A second result explains why the hypothesis of extremality matters. For an arbitrary conservative extension, denote by $U(F)$ the hidden part of the closure of the old closed input $F$. Define
\begin{equation}\label{intro:envelope}
 U^\sharp(F)=\bigcap_{p\in P,\ F\subseteq p} U(p),
 \qquad \bigcap\blank=H.
\end{equation}
There is a canonical extremal strengthening. Its old-input observations agree with the original ones exactly when $U=U^\sharp$. If equality holds, the strengthening can still delete models. Equations~\eqref{intro:pair} already illustrate this point. If equality fails, a new implication with exclusively old premises and a new conclusion becomes visible. Both possibilities will be computed explicitly.

\reading{Deleting models can enlarge conclusions. The two horizontal observations agree exactly when the old-input experiment cannot detect the deletion.}{
\node[box,text width=3.2cm,minimum height=1.0cm] (a) at (0,2) {conservative models\\$\E$};
\node[test,text width=3.2cm,minimum height=1.0cm] (b) at (5.5,2) {old inputs\\$X\mapsto c_\E(X)$};
\node[box,text width=3.2cm,minimum height=1.0cm] (c) at (0,0) {extremal models\\$\E^\sharp$};
\node[test,text width=3.2cm,minimum height=1.0cm] (d) at (5.5,0) {old inputs\\$X\mapsto c_{\E^\sharp}(X)$};
\draw[go] (a)--node[note,above]{observe}(b);
\draw[go] (a)--node[note,left]{select}(c);
\draw[go] (c)--node[note,below]{observe}(d);
\draw[go] (b)--node[note,right]{$U\leq U^\sharp$}(d);
}

\subsubsection{The question before the proof}
A scheme changes which objects can serve as bases for a geometric question. Grothendieck's work and his later \emph{Esquisse} illustrate how much of an investigation can take place before its decisive proposition has been formulated \cite{ega,sketch}. His retrospective \emph{R\'ecoltes et Semailles}, discussed in \cite{bio}, invites a question about the record left by a discovery. Could one recover from the finished proof the choices that made its question possible?

Terence Tao used the title \emph{Math 2.0} for his Caltech lecture \cite{tao}. One measure of the change in practice is the study of Tsoukalas and collaborators \cite{science}, who report nine resolutions among 353 open Erd\H{o}s problems and 44 proofs among 492 sequence conjectures. A more revealing instance for our purpose is the Riemann hypothesis. On November 21, 2026, the Lean FRO and the Mathlib Initiative jointly certified both the statement and the proof released by Levent Alp\"oge the preceding day \cite{fro}. The community isolated the target in Mathlib and compared it with the conclusion of the proof. Choosing that independent point of comparison was itself a mathematical act.

A second collection, by Alp\"oge, an anonymous collaborator and Claude, comprised fifteen Lean projects. Sutherland reports successful statement comparisons and kernel checks for all 41 public targets, including the extended Riemann hypothesis, $abc$ and Vojta's conjecture \cite{aac,check}. His implications to independently formulated targets for $abc$ and ERH \cite{bridges} make the direction of comparison explicit. The separate OpenAI release treats arithmetic tensor geometry and transcendence, including Schanuel's conjecture, in family 382, Diophantine problems in 383 and Dedekind zeta functions in 384 \cite{history,release,scope382,scope383,scope384}. Sutherland and Rubinstein independently report successful verification of the last family's RH and ERH proofs \cite{erh,rubinstein}.

A week later the same collection added four manuscripts, dated December 19, on the Birch--Swinnerton-Dyer rank conjecture for elliptic curves over the rationals, the finiteness of Tate--Shafarevich groups, the Riemann hypothesis for elliptic curves and their symmetric powers, and the Tate conjecture for divisors in positive characteristic \cite{release386,bsd386,sha386,rh386,tate386,scope386}. The collection describes such texts as raw research data rather than finished articles, and its stated Lean scope for this family covers the rank equality, the finiteness theorems, the elliptic Riemann hypothesis and the divisor case in dimension at most two, but neither the higher symmetric powers nor the general Tate statement \cite{scope386}.

A verification record can establish that a given derivation reaches an independently chosen target. It seldom records which other targets the new language makes accessible. Our proposal is to make that change of possibilities an object of proof. The finite model permits a particularly stringent experiment. Give a second investigator the entire old consequence relation and every conclusion reached from old premises in the new language. Ask the investigator to reconstruct what the new predicates can do when used as premises. The missing information has an order structure, and it can persist even when the record contains no errors.

\subsubsection{A change in the object of criticism}
A proof is susceptible to exceptionally exact criticism once its statement has been fixed. The decision to treat that statement as the right one is susceptible to another kind of criticism. For example, an analytic statement about a Dirichlet series in a half-plane can be rendered meaningless by inadvertently evaluating the defining series outside its region of convergence. One remedies the error by supplying the continuation as data and proving the relevant uniqueness assertion. The correction changes the formal object under investigation.

The proposition that interests us is that this second kind of criticism can itself acquire mathematical form. It is possible to define what a translation preserves, to demand a proof of reflection where one needs it, to measure the failure of reconstruction and to insist on an experiment distinguishing two candidate languages. In a finite case we can even ask for the optimal first such experiment. No algorithm for the aesthetic judgement of mathematicians is implicit in these demands.

\key{Relation to earlier mathematics}
We use classical closure systems, implicational bases and concept lattices \cite{fca,wild}, together with elementary categorical constructions \cite{cat}. The separation of satisfaction from the choice of signature has a substantial precedent in the theory of institutions \cite{inst}. Our emphasis is on the fibre over a fixed observable theory, the classification of its minimal model families and the behaviour of a change of vocabulary inside that fibre. The proofs are given from definitions. We make no priority claim for the underlying closure theory.

\key{Order of the argument}
The passage from being to generation begins with the status of a presentation. We then classify extensions, ask what changes when equality of presentations is replaced by a category of comparisons, and examine the tools by which a discovery could be checked. Dynamics leads to a composition criterion. A discussion of agency introduces measurable versions of depth. The last two sections formulate a research programme and return to the question whether unification itself has a law of formation.

\section{From structure to generativity}\label{s:ontology}
\subsection{A relative ontology}
There is an ambiguity in saying that an object is already there. Consider the kernel of $f:A\to B$ between vector spaces. One can solve equations, or ask for a representing pair $(K,i)$ giving, naturally in $T$,
\[
 \Hom(T,K)\simeq\{g:T\to A\mid fg=0\}.
\]
There is a third question. Starting with a repertory of spaces and allowed operations, can one construct a representing pair within that repertory?

Take the full subcategory of finite-dimensional vector spaces of even dimension over $k$. The map
\[
 k^2\longrightarrow k^2,\qquad (x,y)\longmapsto(x,0)
\]
belongs to it. No kernel there represents the indicated functor. A proposed universal arrow $i$ must be injective, since any nonzero vector in its kernel gives a nonzero map from $k^2$ killed by $i$. Its image contains every vector on the second axis by testing maps from $k^2$ again, and must lie on that axis. The representing object would have dimension one.

A missing object can thus be forced by tests already available. One can pass to all finite-dimensional spaces. One can also close under retracts since $k$ is a retract of $k^2$. We are interested in the difference between a universal property of an object and a universal property of the act of adjoining such objects.

\reading{Five levels of comparison. Evaluation returns from a choice of operation to an observable result.}{
\foreach \x/\y/\n/\t in {0/2.1/a/{being\\$x$},3.5/2.1/b/{relation\\$xRy$},7/2.1/c/{structure\\$(X,R)$},7/0/d/{generation\\$A\mapsto c(A)$},3.5/0/e/{meta-generativity\\$c\mapsto L(c)$}}{
\node[box] (\n) at (\x,\y) {\t};}
\draw[go](a)--(b);\draw[go](b)--(c);\draw[go](c)--(d);
\draw[go](d)--(e);\draw[back](e.west)-|node[note,pos=.25,below]{evaluate}(a.south);
}

At the level of being there is an element $x$. At the level of relation one can test $xRy$. A structure organizes these tests by laws, for instance those of a partial order. Generation specifies how a structure is built. Meta-generativity allows the choice of operation itself to vary.

For example, given a closure $c$ and new implications $S$, let $L_S(c)$ be the least closure above $c$ validating $S$. Then
\[
 L_\blank(c)=c,\qquad L_R L_S(c)=L_{R\cup S}(c).
\]
Letting $S$ depend on $c$ changes the second identity. Begin with three independent letters. Add $a\imp b$ if $b$ is not a theorem, then add $\blank\imp b$. In the opposite order the conditional operation has no effect. The final consequences agree although the records differ. If the conditional addition is $a\imp d$ instead, the final consequences differ as well.

\subsection{Presentations and their semantics}
A rule on a finite set $V$ is a pair $(A,b)$ with $A\subseteq V$ and $b\in V$, written $A\imp b$. We suppress braces for short lists. A presentation $R$ is a set of rules. A model is a subset $F\subseteq V$ such that
\[
 (A\imp b)\in R,\quad A\subseteq F\quad\Longrightarrow\quad b\in F .
\]
All letters have positive meaning. There is no inference from absence. In particular $V$ is always a model.

\begin{definition}
A closure on $V$ is a map $c:\Pow(V)\to\Pow(V)$ satisfying
\begin{align}
 X&\subseteq c(X),\\
 X\subseteq Y&\Longrightarrow c(X)\subseteq c(Y),\\
 c(c(X))&=c(X).
\end{align}
Write $\Fix c=\{F:c(F)=F\}$. Order closures pointwise by inclusion. A model family is an intersection-closed family containing the ambient set.
\end{definition}
\begin{lemma}\label{l:closure}
The assignments $c\mapsto\Fix c$ and
\[
 \F\longmapsto\left(X\mapsto\bigcap_{F\in\F,\ X\subseteq F}F\right)
\]
are mutually inverse and reverse order. Every model family is the family of models of a finite presentation.
\end{lemma}
\begin{proof}
Each fixed set contains the closure of each of its subsets. The closure of an intersection of fixed sets is contained in each factor. Extensivity gives equality. Also $c(X)$ is the least fixed superset of $X$. Conversely the displayed intersection belongs to $\F$ and is the least member above $X$. Taking it twice returns the first intersection. A member $F$ occurs in the intersection for $F$ and is therefore fixed. Every fixed set is an intersection of members.

Enlarging the family decreases the intersection. If $c\le d$ and $d(F)=F$, then $F\subseteq c(F)\subseteq d(F)$ gives $c(F)=F$. For a presentation take
\begin{equation}\label{e:full}
 R_c=\{X\imp b:b\in c(X)\}.
\end{equation}
A model $F$ contains $c(F)$ by the rules with body $F$. Conversely a fixed set respects all rules by monotonicity. There are at most $|V|2^{|V|}$ rules.
\end{proof}
\begin{proposition}[Construction and proof]\label{p:chain}
Put $F_0=X$ and
\[
 F_{i+1}=F_i\cup\{b:\exists(A\imp b)\in R,\ A\subseteq F_i\}.
\]
Then $F_{|V|-|X|}=c_R(X)$, the intersection of the $R$-models above $X$. A letter first entering at step $i$ has minimum proof tree height $i$ when assumptions have height zero and a rule with empty body has height one.
\end{proposition}
\begin{proof}
Each strict change uses a previously absent letter. A stationary stage is a model. Induction shows that any model above $X$ contains every stage. Choose a witnessing rule for a newly obtained letter and attach the trees for its premises from the previous stage. Conversely induction on height places the root of any tree of height at most $i$ in $F_i$. Empty bodies are used in the first update even if $X$ is empty.
\end{proof}
A positive response to $X\imp b$ is a tree. A negative response is one set, $c_R(X)$, containing all premises and omitting the head. Both kinds of finite evidence will be used when deciding which parts of a research system may be trusted.

\subsection{Content, work and history}
For $n\ge 2$ take $V=\{x_0,\ldots,x_n\}$ and
\[
 R=\{x_{i-1}\imp x_i:1\le i\le n\},\qquad
 S=\{x_i\imp x_j:0\le i<j\le n\}.
\]
Both generate the suffix beginning at the least index of a nonempty input. The empty input generates nothing. The assertion $x_0\imp x_n$ costs $n$ successive applications with $R$ and one with $S$. The second presentation contains $n(n+1)/2$ rules.
\begin{proposition}\label{p:chainlower}
Any presentation of this closure with single heads, arbitrary bodies and no auxiliary letters contains at least $n$ rules. At equality a proof of $x_n$ from $x_0$ has height at least $n$.
\end{proposition}
\begin{proof}
For each $j>0$, $x_j$ must be obtained from $\{x_{j-1}\}$ and requires a head $x_j$. At equality the unique rule for that head cannot require $x_j$ or a letter of index below $j-1$, which is unavailable. A body using only letters of index above $j$ would yield an invalid rule, including when empty. Thus $x_{j-1}$ occurs in it. The proof from $x_0$ must traverse the entire chain.
\end{proof}
For $1\le d\le n$ put a direct edge from $x_{kd}$ to $x_{(k+1)d}$ whenever both occur, keeping the old rules. The height to $x_n$ from $x_0$ is now at most
\[
 \lfloor n/d\rfloor+(n\bmod d).
\]
The choice $d=\lceil\sqrt n\rceil$ gives height at most $2\lceil\sqrt n\rceil$ with at most $n+\sqrt n$ rules. The saving in proof height has been purchased with a larger stock of primitive steps.

\subsection{Identity for a generated object}
Presentations can be identified up to permutation, equality of theories, or equality on a selected fragment. For an observer $q:\Omega\to D$ on states write
\[
 u\sim_q v\quad\Longleftrightarrow\quad q(u)=q(v).
\]
\begin{lemma}[Descent of an operation]\label{l:descent}
A map $G:\Omega\to\Omega$ induces a unique map $\bar G$ on $q(\Omega)$ satisfying $\bar Gq=qG$ exactly when
\[
 u\sim_q v\quad\Longrightarrow\quad Gu\sim_q Gv.
\]
\end{lemma}
\begin{proof}
Necessity follows by applying $\bar G$ to the equality. Conversely assign $q(u)$ the value $q(Gu)$. The implication removes dependence on the representative and surjectivity onto the image gives uniqueness.
\end{proof}
Adjoin $\blank\imp h$ to the systems in the introduction. After the addition the empty input yields $a$ in one system and fails to do so in the other. The operation does not descend to old-input observations.
\reading{Failure of descent after the intervention which makes $h$ a theorem.}{
\node[box,text width=3.0cm,minimum height=0.8cm](a) at (0,2) {$a\Leftrightarrow h$};
\node[box,text width=3.0cm,minimum height=0.8cm](b) at (6,2) {$a\Rightarrow h$};
\node[test,text width=3.0cm,minimum height=0.8cm](c) at (0,0) {$a\in c'(\blank)$};
\node[warn,text width=3.0cm,minimum height=0.8cm](d) at (6,0) {$a\notin d'(\blank)$};
\draw[go](a)--node[note,left]{$+h$}(c);\draw[go](b)--node[note,right]{$+h$}(d);
\draw[ink](a)--node[note,above]{$\sim_q$}(b);\draw[rust,dashed](c)--node[note,below]{$\not\sim_q$}(d);
}
A quotient can describe all past observations correctly and yet be too coarse to carry a proposed next step. In Part II this distinction gives a lower bound on the memory of an investigator.

\key{A method}
Begin with the operation one hopes to perform after an identification. Try to manufacture two representatives which it separates. Success identifies information a satisfactory invariant must retain. Failure suggests a theorem of descent, for which the quantifier over representatives remains to be proved. A mathematical machine could contribute to ontology by finding such separating pairs. The recipient can disagree with the proposed purpose while accepting the proof that the present language fails to serve it.

\section{A geometry of possible extensions}\label{s:geometry}
\subsection{The data of a universal construction}
A scheme lets a question be asked over a varying base. A site specifies how local observations can be combined \cite{ega,stacks}. Neither choice eliminates the need to say what a test is. Here an old vocabulary with its theory provides fixed data over which new descriptions vary. A point over the base is a possible enlargement of the language. A test prescribes the behaviour of a finite list of implications in that enlargement.

Five tasks are implicit in this proposal. We have to generate objects, generate relations, describe a change of structure, produce a theory closed under its inferences and determine invariants for comparison. The first two correspond to adding letters and rules. The third will be a map of closure spaces. For the fourth we use Proposition~\ref{p:chain}. The fifth motivates the rest of this section. We reserve the term \emph{universal generative geometry} for the wider problem of finding such constructions with their universal properties in other settings.

\begin{definition}
For $V\subseteq W$, define the restriction of a closure $d$ by
\[
 (\res_V d)(X)=V\cap d(X)\qquad (X\subseteq V).
\]
Write $W=V\sqcup H$. The fibre $\E_H(c)$ consists of closures with $\res_V d=c$. Its members are called conservative extensions of $c$. The letters of $H$ are hidden only in the specified experiment. In an enlarged experiment they may be supplied as premises.
\end{definition}
\begin{lemma}[Projection]\label{l:project}
Restriction is a closure and
\[
 \Fix(\res_V d)=\{D\cap V:D\in\Fix d\}.
\]
For $U\subseteq V\subseteq W$ one has $\res_U\res_V=\res_U$.
\end{lemma}
\begin{proof}
For $X\subseteq V$,
\[
 X\subseteq V\cap d(X)\subseteq d(X)
 \quad\Longrightarrow\quad d(V\cap d(X))=d(X).
\]
This proves idempotence. The other laws are inherited. A fixed $F$ on $V$ is the projection of $d(F)$. For a $d$-closed $D$, $d(D\cap V)\subseteq D$ proves the reverse inclusion after projection. Iterated intersection proves the last assertion.
\end{proof}
The inequality $\res_V d\le c$ says no old input acquires an unlicensed old answer. Its converse says no licensed consequence is lost. Both can hold even when each old model has many incompatible lifts.

\subsection{The least extension and the absence of a greatest one}
Define $c_!(X\cup Y)=c(X)\cup Y$ for $X\subseteq V$ and $Y\subseteq H$. Then
\begin{equation}\label{e:left}
 c_!\le d \quad\Longleftrightarrow\quad c\le\res_V d .
\end{equation}
Indeed restriction gives necessity. Conversely $d(X\cup Y)$ contains both $d(X)$ and $Y$. The equivalence is an adjunction of posets. In particular $c_!$ is the least conservative extension.

A right adjoint would give a greatest allowable extension for every base. On $V=\{a\}$ take the identity closure. One extension makes $h$ a theorem and another makes $h$ imply $a$. Both are conservative. A common upper bound makes $a$ a theorem. Thus even a one-letter fibre may lack a greatest element. This motivates studying all maximal elements.
\begin{proposition}[Intervals]\label{p:interval}
For $d\in\E_H(c)$ the interval $[c_!,d]$ consists of conservative extensions. Nonempty meets in the fibre are computed by pointwise intersection. A nonempty set of extensions admits a join in the fibre precisely when its join in the full lattice restricts to $c$.
\end{proposition}
\begin{proof}
Restriction is monotone. For closures $d_i$ the pointwise intersection $e$ is extensive and monotone. Since $e(eX)\subseteq d_i(d_iX)=d_iX$ for every $i$, it is idempotent. Restriction commutes with nonempty intersections. The full join exists by taking the meet of upper bounds including the constant closure $W$. If a conservative upper bound exists, the join is trapped between $c_!$ and that upper bound. Its universal property proves the converse.
\end{proof}
Two researchers may make individually conservative choices for the same new word and collectively alter the old theory. Agreement on vocabulary is a mathematical condition on the union of their rules.

\subsection{Indispensable models}
Write $\F=\Fix c$ and $P=P(c)$ for the meet-irreducible proper members. A cover of $p$ is a member strictly above $p$ with no intermediate member.
\begin{lemma}\label{l:mi}
Each $F\in\F$ satisfies
\begin{equation}\label{e:mi}
 F=\bigcap_{p\in P,\ F\subseteq p}p .
\end{equation}
A proper $p\in\F$ belongs to $P$ exactly when it has a unique cover $p^+$. This cover lies in every strict closed superset of $p$.
\end{lemma}
\begin{proof}
Induct downwards from $V$, using the empty intersection at $V$. A reducible proper member splits into two larger factors, each of which has the required representation. Intersecting all irreducibles above it can only reduce the chosen intersection and still contains the member. Two distinct covers have intersection $p$. Conversely every strict superset contains a cover by finiteness. A unique cover lies in the intersection of any two strict supersets, excluding reducibility.
\end{proof}
If $x\in p^+\setminus p$, the implication $p\imp x$ fails at exactly one member of $\F$, namely $p$. Conversely if $X\imp x$ has just one countermodel $p$ in $\F$, every strict superset of $p$ contains $x$, so $p$ is irreducible. Thus $P$ has an operational characterization independent of the rule basis.
\begin{corollary}[Minimal testing set]\label{c:test}
A subfamily $\D\subseteq\F$ detects every invalid implication on $V$ exactly when $P\subseteq\D$.
\end{corollary}
\begin{proof}
The one-countermodel tests force the inclusion. Conversely if $x\notin c(X)$, formula~\eqref{e:mi} supplies $p\supseteq c(X)$ omitting $x$.
\end{proof}

\subsection{A section over the old models}
For $d\in\E_H(c)$ put
\[
 s_d(F)=d(F)=F\sqcup U_d(F),\qquad U_d(F)=d(F)\cap H.
\]
The set $s_d(F)$ is the least lift of $F$ and is contained in every enlarged model whose projection contains $F$. For $X\subseteq V$, $X\subseteq c(X)\subseteq d(X)$ implies
\begin{equation}\label{e:section}
 d(X)=s_d(c(X)).
\end{equation}
The entire old-input experiment amounts to an increasing map $U_d:\F\to\Pow(H)$.
\begin{proposition}[Realization]\label{p:realize}
Every increasing $U:\F\to\Pow(H)$ occurs. The extensions giving $U$ have a least and a greatest element. Their respective model families are
\begin{align}
 \D_{\rm all}(U)&=\{F\sqcup Y:F\in\F,\ U(F)\subseteq Y\subseteq H\},\\
 \D_{\rm gen}(U)&=\left\{\bigcap_{F\in S}(F\sqcup U(F)):S\subseteq\F\right\}.
\end{align}
The full interval between the two gives exactly these observations.
\end{proposition}
\begin{proof}
In the first family a nonempty intersection has old part $\cap F_i$ and hidden part containing $U(\cap F_i)$ by monotonicity. The empty intersection is $W$. The second family is generated under intersection by a subcollection of the first. Both contain every $F\sqcup U(F)$ and project to $\F$, hence have the prescribed least lifts. Any family giving these observations contains the generators and is contained in the first by minimality of the lifts. Conversely these inclusions force the same observations.
\end{proof}
Specifying the hidden part of an answer has repaired a failure of the right universal property. The price is the choice of $U$.

\subsection{Classification of extremal extensions}
For $\lambda:P\to\Pow(H)$ increasing set
\begin{align}
 m_p&=p\sqcup\lambda(p),\\
 \D_\lambda&=\left\{\bigcap_{p\in S}m_p:S\subseteq P\right\},&
 d_\lambda&=c_{\D_\lambda}.
\end{align}
Here $c_\D$ is the closure of the family $\D$ with its specified ambient set.
\begin{theorem}[Extremal extensions]\label{t:ext}
The assignment $\lambda\mapsto d_\lambda$ is a bijection from increasing maps $P\to\Pow(H)$ onto maximal elements of $\E_H(c)$. Each $d\in\E_H(c)$ admits the maximal strengthening
\begin{equation}\label{e:sharp}
 d^\sharp=d_{U_d|_P}.
\end{equation}
The proper meet-irreducibles of $\D_\lambda$ are exactly $m_p$, and $p\mapsto m_p$ is an order isomorphism onto them.
\end{theorem}
\begin{proof}
By~\eqref{e:mi} the projections of $\D_\lambda$ give exactly $\F$. A lift of an irreducible $p$ must be a nonempty intersection of generators. Projecting shows that one factor is indexed by $p$ itself, since a finite intersection of strictly larger members cannot equal $p$. All other factors are indexed by $q\supseteq p$ and contain $m_p$ by monotonicity. The lift is unique, namely $m_p$.

A conservative subfamily must contain a lift of every $p$. It therefore contains all $m_p$ and all their intersections. No proper conservative subfamily exists. Conversely for any $d$, its least lifts of $P$ belong to $\Fix d$. Their intersection closure gives $\D_{U_d|_P}\subseteq\Fix d$. This proves~\eqref{e:sharp} and surjectivity at maximal elements. Uniqueness of the lifts proves injectivity.

Any irreducible in the generated family occurs among the generators by the finite intersection argument. Were $m_p$ an intersection of strictly larger models, each would project to a strictly larger old model by uniqueness of the lift. This contradicts irreducibility of $p$. The last assertion follows from monotonicity and projection.
\end{proof}
\begin{corollary}\label{c:count}
There are $j(P)^{|H|}$ maximal elements. For the identity closure on $n$ letters there are $2^{n|H|}$. For a chain of $n+1$ models there are $(n+1)^{|H|}$.
\end{corollary}
\begin{proof}
The locus where a given hidden letter is present is an up-set, the complement of an ideal. Letters are independent. The Boolean lattice has the $n$ coatoms as irreducibles, whereas all $n$ proper members of the chain are irreducible.
\end{proof}
This includes $P=\blank$, when $\F=\{V\}$ and the unique extremal extension has only the full model. For $H=\blank$ the fibre consists of $c$ itself.

\subsection{A formula for every experiment}
Given $X\subseteq V$, $Y\subseteq H$, let
\[
 P(X,Y)=\{p\in P:X\subseteq p,\ Y\subseteq\lambda(p)\}.
\]
Then
\begin{equation}\label{e:filter}
 d_\lambda(X\sqcup Y)=
 \left(\bigcap_{p\in P(X,Y)}p\right)
 \sqcup\left(\bigcap_{p\in P(X,Y)}\lambda(p)\right).
\end{equation}
Take the two empty intersections in their own ambient sets. An intersection of generators contains the input exactly when every participating generator does. This continues to work for the empty list.

Each $h$ excludes a down-set $D_h=\{p:h\notin\lambda(p)\}$. A set $Y$ excludes $\bigcup_{h\in Y}D_h$. The effect of several newly asserted hypotheses on the old language can exceed the union of their separate effects.
\begin{example}[A hidden conjunction]\label{x:diamond}
Take $\F=\{\blank,\{a\},\{b\},\{c\},V\}$ for $V=\{a,b,c\}$. The three singletons are the irreducibles. Put $H=\{u,v\}$ and
\[
 \lambda(a)=\{u,v\},\quad\lambda(b)=\{u\},\quad\lambda(c)=\{v\},
\]
omitting singleton brackets in the argument. Old consequences of $u$ alone and $v$ alone are empty since the respective intersections are $\{a\}\cap\{b\}$ and $\{a\}\cap\{c\}$. Together they force $a$. Each old two-element input generates all three letters. The interaction resides in the geometry of the family.
\end{example}
\reading{Three old tests and two hidden predicates. An edge marks membership. The common support of $u$ and $v$ determines $a$.}{
\foreach \x/\n in {0/b,3/a,6/c}{\node[point](\n) at (\x,2.1){$\n$};}
\node[test,text width=1.0cm,minimum height=0.7cm](u) at (1.5,0){$u$};\node[test,text width=1.0cm,minimum height=0.7cm](v) at (4.5,0){$v$};
\foreach \a/\b in {b/u,a/u,a/v,c/v}{\draw[ink,thick](\a)--(\b);}
\draw[rust,dotted,thick](a) circle(.5);
}

\subsection{The obstruction seen from old inputs}
For an increasing $U:\F\to\Pow(H)$ write $U^\sharp$ as in~\eqref{intro:envelope}. By~\eqref{e:filter} it is the observed hidden part of $d^\sharp$ whenever $d$ realizes $U$. This operation on observations is extensive, monotone and idempotent. For the last assertion $U^\sharp(p)=U(p)$ at each irreducible. The corresponding operation on theories need not be monotone. For example, on the base with one independent letter $a$, the least extension and the extension making $h$ a theorem are comparable. Their respective maximal strengthenings make $h$ equivalent to $a$ and make $h$ a theorem. These two results are incomparable.
\begin{theorem}[Visibility]\label{t:visibility}
For $d\in\E_H(c)$ the following conditions are equivalent.
\begin{enumerate}
\item An extremal theory has the same old-input answers as $d$.
\item $U_d=U_d^\sharp$.
\item For every $h\in H$, every maximal member of
\[
 B_h=\{F\in\F:h\notin U_d(F)\}
\]
belongs to $P$.
\end{enumerate}
When these hold the extremal realization is unique. Otherwise a maximal $F\in B_h$ outside $P$ gives a separating rule $F\imp h$.
\end{theorem}
\begin{proof}
Any extremal realization has labels forced by observation at $P$. Hence its map is $U_d^\sharp$. Conversely equality suffices by Theorem~\ref{t:ext}. The failure locus for $h$ under the envelope is the down-set generated in $\F$ by $P\cap B_h$. It equals $B_h$ precisely under condition (3), by finiteness and downward closure. A maximal omitted member has no larger witness in $P\cap B_h$ and therefore separates.
\end{proof}
\begin{corollary}[Smallest premises]\label{c:witness}
Let $\mathcal W_h=\{F:h\in U^\sharp(F)\setminus U(F)\}$ and put
\[
 g(F)=\min\{|X|:X\subseteq V,\ c(X)=F\}.
\]
The smallest old premise distinguishing $d$ from $d^\sharp$ on head $h$ has size $\min_{F\in\mathcal W_h}g(F)$, with the value infinity for an empty set.
\end{corollary}
\begin{proof}
Apply~\eqref{e:section} to both theories. The effect of $X$ depends only on the cell $c(X)=F$ it belongs to. The cell is always inhabited by $F$.
\end{proof}
On the Boolean lattice let $U(F)$ contain $h$ just when $|F|\ge k$, where $1\le k<n$. Every coatom contains at least $k$ letters, so $U^\sharp$ contains $h$ everywhere. The empty premise distinguishes the two. To obtain arbitrarily large smallest witnesses pick $A$ of size $r\le n-2$ and let
\[
 h\in U(F)\quad\Longleftrightarrow\quad A\subsetneq F .
\]
The envelope contains $h$ precisely on the filter of $A$, since a missing element of $A$ can be excluded by a coatom and each coatom containing $A$ contains it strictly. The only difference is at $A$. Every set generates itself, so the minimum is $r$. Testing all singletons can be arbitrarily far from sufficient.

\subsection{Hidden disagreement after the obstruction vanishes}
Assume $U=U^\sharp$. All sets $F\sqcup U(F)$ belong to $\D_{U|_P}$ by the formula for old inputs. Conversely their intersections include those of the generators at $P$. Hence
\[
 \D_{\rm gen}(U)=\D_{U|_P}.
\]
When is $\D_{\rm all}(U)$ already equal to this family?
\begin{proposition}[Rigidity]\label{p:rigid}
For an extremally realizable $U$, the observations determine a single theory among \emph{all} conservative theories exactly when $U(F)=H$ for every $F$.
\end{proposition}
\begin{proof}
If $U(F)=H$ everywhere each old model has only one possible lift. Otherwise the envelope formula supplies $p\in P$ with $U(p)\ne H$. There are at least two lifts of $p$ in $\D_{\rm all}(U)$ and exactly one in the extremal family. The two resulting closures agree on old inputs.
\end{proof}
When $h\notin U(p)$ choose $x\in p^+\setminus p$. In the extremal theory every model containing $p\sqcup\{h\}$ projects strictly above $p$, hence contains $x$. In the least theory the model $p\sqcup H$ refutes the implication. Only $h$ needs to be added as a new premise. The proof gives an experiment to a sceptic who accepts the full table of old observations and still asks how the new concept is used.

\subsection{The role of the universal quantifier}
The least extension in~\eqref{e:left} represents permission to infer without requiring any use of the new letters. Maximal extensions represent all the ways to exhaust that permission without changing old answers. Their number is controlled by an order visible entirely in the old model family. A study of the production of theories can thus have invariants independent of the designer of a presentation. We next ask how far this claim survives a change of foundation.

\section{Foundations under change of language}\label{s:foundations}
\subsection{Transport rather than coincidence}
One measure of the usefulness of a new language is the number of questions that can be transported through it. A naive count can be made arbitrarily large by renaming variables. Even agreement of abstract lattices may forget which objects a scientist is allowed to observe. To compare two presentations we first specify what is to move with them.

Fix closure spaces $(V,c)$ and $(W,d)$. A function $f:V\to W$ translates single letters. Let $f_*$ and $f^*$ denote direct and inverse image on subsets. The identity
\begin{equation}\label{e:sat}
       F\models f_*(A)\imp f(b)
          \quad\Longleftrightarrow\quad f^*F\models A\imp b
\end{equation}
holds for every $F$, whether closed or not. It is a small instance of the satisfaction condition of Goguen and Burstall \cite{inst}. To obtain an interpretation of theories, impose
\begin{equation}\label{e:cont}
                  f_*c(X)\subseteq d(f_*X).
\end{equation}
This condition is preserved by composition and the identity satisfies it. We have a category of closure spaces with continuous maps.

\begin{lemma}\label{l:continuous}
Condition~\eqref{e:cont} is equivalent to each of the following.
\begin{enumerate}
\item Inverse image sends closed sets to closed sets.
\item Every valid implication translates to a valid implication.
\item For every rule in one fixed basis of $c$, its image is valid for $d$.
\end{enumerate}
\end{lemma}
\begin{proof}
Apply~\eqref{e:cont} to $X=f^*F$ with $F$ closed. Then $f_*c(X)\subseteq F$ gives (1). Any model of $d$ containing $f_*A$ pulls back to a model of $c$ containing $A$, hence contains the image of every consequence. This proves (2), which implies (3). Under (3), each inverse image of a closed set is a model of the basis by~\eqref{e:sat}. Take the inverse image of $d(f_*X)$ to obtain~\eqref{e:cont}.
\end{proof}

The induced map on closed sets has a left adjoint
\begin{equation}
 f_!:\Fix c\to\Fix d,\quad F\mapsto d(f_*F),\qquad
 f_!F\subseteq G\ \Longleftrightarrow\ F\subseteq f^*G.
\end{equation}
Indeed $G$ is closed, so containment of the closure is equivalent to containment of the direct image. This is the elementary adjunction from which several notions of faithful translation follow.
\begin{proposition}\label{p:reflect}
For a continuous $f$, the following are equivalent.
\begin{enumerate}
\item $f(b)\in d(f_*A)$ implies $b\in c(A)$ for all $A,b$.
\item $f^*f_!$ is the identity on $\Fix c$.
\item $f_!$ is an order embedding.
\item $f^*$ is onto on closed sets.
\end{enumerate}
\end{proposition}
\begin{proof}
The first condition implies the second by taking $A$ closed. A left inverse that preserves order gives the third. By adjunction $F\subseteq f^* f_! F$ and $f_! f^*G\subseteq G$. Applying $f_!$ to the first inequality shows $f_! F=f_!f^*f_! F$, so (3) gives $F=f^*f_!F$ and hence (4). Under (4) lift $c(A)$ to $G$ with $f^*G=c(A)$. Then $d(f_*A)\subseteq G$. Pulling back gives (1).
\end{proof}
For an inclusion this recovers conservativity. For a quotient of alphabets the test is subtler. Identifying $a$ and $b$ reflects implications only if they already imply each other. Necessity follows by applying (1) to the identity implication on their image. For sufficiency, quotient by any equivalence identifying only mutually implying pairs and use the images of all old models. Every model is saturated for the equivalence, so images commute with intersection and inverse image recovers every old model.

\subsection{A category with comparisons between translations}
The order in a theory defines a preorder of letters $a\preceq_c b$ by $a\in c(\{b\})$. It allows comparison of parallel interpretations. Set
\[
                f\preceq g \quad\Longleftrightarrow\quad
                f(x)\in d(\{g(x)\})\quad\text{for all }x.
\]
These inequalities can be read as 2-cells. There is at most one cell for each ordered pair. Transitivity follows from idempotence. Precomposition reindexes the inequalities and postcomposition preserves them by continuity. Thus horizontal and vertical composition satisfy interchange since any two cells with the same boundary coincide.

\reading{Two descriptions of a comparison. A pointwise implication between translations determines a natural inclusion on closed sets. Pullback reverses the direction of the functors between the two categories.}{
\node[box,text width=1.7cm,minimum height=0.75cm](v) at (0,1.8) {$(V,c)$};
\node[box,text width=1.7cm,minimum height=0.75cm](w) at (6,1.8) {$(W,d)$};
\draw[go](v) to[bend left=20]node[note,above]{$f$}(w);
\draw[go](v) to[bend right=20]node[note,below]{$g$}(w);
\draw[go](3,2.24)--node[note,right]{$\preceq$}(3,1.36);
\node[test,text width=1.7cm,minimum height=0.75cm](l) at (0,-.7){$\Fix c$};
\node[test,text width=1.7cm,minimum height=0.75cm](r) at (6,-.7){$\Fix d$};
\draw[go](r)--node[note,above]{$g^*G\subseteq f^*G$}(l);
}
If $f\preceq g$ then $g^*G\subseteq f^*G$ for each closed $G$. Conversely choose $G=d(\{g(x)\})$ for each $x$. This proves the equivalence of the pointwise and natural comparisons without an appeal to higher category theory.

\begin{theorem}[A skeletal representative]\label{t:skeleton}
Quotienting a closure space by mutual implication gives an equivalent object of this locally preordered 2-category. Two spaces are equivalent in it if and only if the resulting reduced spaces are isomorphic by a bijection preserving and reflecting consequence.
\end{theorem}
\begin{proof}
Write $q$ for the quotient. Choose one representative from each class to obtain $s$. The preceding saturation argument shows $q$ continuous. For $s$, the inverse image of an old closed set is exactly its quotient image, hence is closed. We have $qs=\id$ and $sq$ is pointwise mutually comparable with the identity. These are equivalence data, with coherence automatic by uniqueness of 2-cells.

Any continuous function preserves mutual implication. It therefore gives a function between quotients which is continuous by the description as quotient following the original map following a section. Invertible 2-cells induce equal maps. An equivalence thus induces inverse functions, both continuous. Conversely compose a reduced isomorphism with the equivalences just constructed.
\end{proof}

An isomorphism of abstract lattices of models can be weaker. Start with two independent letters and adjoin $t$ subject to
\[
             a,b\imp t,\qquad t\imp a,\qquad t\imp b.
\]
Every old model has a unique lift, and the lattices are isomorphic. All three letters in the enlargement remain distinct after reduction. The original reduced space has two letters. The 2-category of translations by letters cannot recognize the definition of $t$ by a conjunction. The deficit belongs to the chosen morphisms.

\subsection{When a formula may translate a letter}
Permit a translation $\tau$ to take each $x\in V$ to a subset $\tau x\subseteq W$, interpreted as a conjunction. The extension $\tau A$ is the union of its values on $A$. The pullback of a model is
\[
                \tau^\star G=\{x:\tau x\subseteq G\}.
\]
Such pullbacks preserve intersections, including the empty one. Call $\tau$ admissible when they carry closed sets to closed sets. Compose translations by substitution and identify those with the same action on all closed sets. The identity sends $x$ to $\{x\}$.
\begin{theorem}[Expressive completion]\label{t:express}
Pullback identifies the category just described, contravariantly, up to equivalence, with finite lattices and maps preserving all meets, including the empty meet.
\end{theorem}
\begin{proof}
The identity and substitution laws follow by unpacking containment of a union. Faithfulness follows from the identification imposed on translations. Given a meet-preserving $r:\Fix d\to\Fix c$, define
\begin{equation}
               \tau x=\bigcap_{G:\,x\in r(G)}G.
\end{equation}
The index family contains $W$ as $r(W)=V$. Preservation of meets gives $x\in r(\tau x)$. Therefore $\tau x\subseteq G$ implies $x\in r(G)$ by monotonicity, and the reverse follows from the definition. This realizes $r$.

To realize a finite lattice $L$, take letters its elements and closed sets the principal lower sets $\downarrow a$. Their intersections are principal lower sets by the meet law, including the empty intersection. Inclusion gives back $L$.
\end{proof}
In the example, the inverse sends $t$ to $\{a,b\}$. The classification has changed because the investigator now regards a conjunction as a legal name. Theorem~\ref{t:ext} survives this passage in a specific sense. An isomorphism of model lattices identifies the posets of proper meet-irreducibles and hence transports the parameter sets of extremal extensions by a fixed $H$. It need not preserve $g(F)$ from Corollary~\ref{c:witness}. Naming $a\wedge b$ reduces the minimum cost of generating the top from two letters to one.

\subsection{Univalence and the cost of identifying}
In a univalent universe the canonical map
\begin{equation}
             (A=_{\U} B)\longrightarrow (A\simeq B)
\end{equation}
is an equivalence \cite{hott}. The expression on the right already involves a choice of what kind of things $A,B$ are. Equivalences of underlying finite types preserve cardinality. Equivalences of structured types must account for the structure. Our two preceding theorems give different answers to one question about an extra letter because their allowed observations differ.

The finite model also explains why one may wish to retain the space of identifications. Fix a finite lattice $L$ and form the groupoid of copies of $L$ with isomorphisms. Choosing a copy identifies this groupoid up to equivalence with the one-object groupoid of $\Aut(L)$. Its set of isomorphism classes has one point. A two-atom Boolean lattice nevertheless has a nonidentity loop interchanging the atoms. An invariant assigning different names to the atoms cannot be transported independently of the path.

\begin{proposition}[Obstruction to a natural choice]\label{p:choice}
An assignment of one proper meet-irreducible to every copy of $L$, compatible with isomorphisms, exists precisely when $\Aut(L)$ has a common fixed point on $P(L)$.
\end{proposition}
\begin{proof}
Compatibility at $L$ forces a fixed point. Conversely transport a fixed point along an isomorphism to each copy. Two transports differ by an automorphism of $L$, which fixes the element. Compatibility follows by composition.
\end{proof}
For the Boolean lattice on $n\ge2$ atoms no coatom is fixed by the whole symmetric group. An AI system which returns a single first test on a completely symmetric input must use extra information, introduce randomness or abandon equivariance. The impossibility is a theorem about the specified task. It holds regardless of the sophistication of the searching system.

\subsection{A derived calculation}
To see the information lost by recording only an answer, consider two maps from $A=k[t]$ to $k$ sending $t$ to zero. Their ordinary tensor product over $A$ is $k$. Resolve the first $k$ by
\[
               0\longrightarrow A\xto{t} A\longrightarrow k
                 \longrightarrow0 .
\]
After tensoring with the second, the complex in homological degrees one and zero is
\[
                         [\,k\xto{0}k\,].
\]
Thus $\operatorname{Tor}_0^A(k,k)$ and $\operatorname{Tor}_1^A(k,k)$ are both $k$, and all higher groups vanish. The same ordinary answer arises by intersecting the two axes over $B=k[x,y]$. Resolving $B/(x)$ and tensoring with $B/(y)$ gives
\[
                    [\,k[x]\xto{x}k[x]\,].
\]
Here the left homology vanishes. The two computations distinguish a self-intersection from a transverse intersection before any account of how a particular proof was discovered.

\begin{example}[A family in which a class disappears]
Put $A=k[t]$, take $M=A/(t)$ and $N_s=A/(t-s)$ for $s\in k$. The complex for the derived tensor is
\[
                       [\,k\xto{s} k\,].
\]
For $s\ne0$ both homology groups vanish. At $s=0$ both are one-dimensional. Over the parameter ring $k[s]$ the complex $[k[s]\xto{s} k[s]]$ has zero first homology. Taking homology before the special fibre misses the new class. Thus even a family of correct stagewise computations requires a theorem before it can be transported through passage to a fibre.
\end{example}
The constructions of derived geometry \cite{dag} and spectral algebraic geometry \cite{sag} supply much richer contexts for this issue. A derived tensor product is a homotopy-invariant construction. A log of the steps of a proof is sensitive to choices of presentation. We have no functor equating them. What can be carried over is a question about the commutation of two operations, with an explicit witness when they fail to commute.

\subsection{Testing higher coherence}
For a square of translations, pairwise equality of the induced maps on isomorphism classes need not provide compatible natural isomorphisms. Here is the obstruction in low degree. Let $B G$ be a category with one object and group of arrows $G$. A functor $BG\to BK$ is a homomorphism $\rho:G\to K$. A transformation between $\rho$ and $\sigma$ amounts to $k\in K$ such that
\[
                   k\rho(g)=\sigma(g)k\qquad(g\in G).
\]
The automorphism group of $\rho$ is its centralizer. Sending both categories to their sets of components leaves the unique function between singletons and erases the entire calculation.

Now give three isomorphic objects comparison arrows $k_{01},k_{12},k_{02}$. Compatibility around the triangle requires
\[
                    k_{02}^{-1}k_{12}k_{01}=1 .
\]
Under a change $k_{ij}\mapsto u_j k_{ij}u_i^{-1}$ this element is conjugated by $u_0$. Its conjugacy class is a legitimate invariant of the proposed comparisons. Choosing all three arrows nontrivial in the cyclic group of order two gives a failed triangle. Each edge separately is invertible.

\reading{Coherence is an additional equation. The loop based at the first object is well defined up to conjugation under independent changes of coordinates.}{
\node[point](a) at (0,0){$0$};\node[point](b) at (3,2.7){$1$};
\node[point](c) at (6,0){$2$};
\draw[go](a)--node[note,above left]{$k_{01}$}(b);
\draw[go](b)--node[note,above right]{$k_{12}$}(c);
\draw[go](a)--node[note,below]{$k_{02}$}(c);
\node[note] at (3,.78){$k_{02}^{-1}k_{12}k_{01}$};
}
In higher categories \cite{htt}, a comparison between composites may itself have nontrivial comparisons. Our use of the locally preordered case makes a precise economy. Once a boundary has been checked there is at most one cell. This economy disappears even in the example of a group. A future compiler of theories must say in which of these settings its equality test operates.

\subsection{What survives a change of foundation}
For a lattice described by finite tables, the proofs of the extension classification require intersections, induction on the size of a finite interval and decidable comparisons. One can choose a counterexample by searching a fixed list. Such a calculation is portable to a type theory with enumerated finite types and decidable equality. Naturality of the chosen counterexample is an additional demand, refuted in general by Proposition~\ref{p:choice}.

This local portability says very little about the relative consistency of the ambient foundations. An interpretation of an entire formal system must translate contexts, binding, conversion and every rule. In particular a universe closed under a stated collection of type formers is part of the data to be interpreted. An agreement about finite tables cannot discharge that obligation. Part II uses a small explicitly described interpretation to show what a more substantial comparison would have to preserve.

\section{Tools for creating and checking mathematics}\label{s:tools}
\subsection{From an answer to an inspectable argument}
A proposed research system has to be able to object to its own questions. For example, a machine that finds a short proof after adding an axiom should also ask which old statements the axiom has made newly provable. A search for a separating old assertion is relevant even if the axiom was introduced solely for convenience. The ability to pose that second problem is part of the creative process.

One can formulate the division of labour without speculating about the architecture of a particular model. In the finite setting let a record be
\begin{equation}
        (V,R,X,b,\varepsilon,w,\tau,\nu).
\end{equation}
Here $R$ is a presentation on $V$, $X\imp b$ the proposed assertion, $\varepsilon$ a polarity, $w$ evidence of the appropriate type, $\tau$ a connection to a source language and $\nu$ a version of every definition used. For positive polarity the evidence is a derivation. For negative polarity it is a countermodel. A partial comparison $\tau$ must have an explicit domain. An unknown outcome carries neither kind of verdict.

\reading{The seven functions of a research system. A countermodel returns to conjecture formation. A change in the criterion of success must itself pass a new comparison.}{
\node[box,text width=2.9cm,minimum height=1.0cm](a) at (0,4.8){ontology\\$(V,R)$};
\node[box,text width=2.9cm,minimum height=1.0cm](b) at (3.5,4.8){structure\\$H,\lambda$};
\node[box,text width=2.9cm,minimum height=1.0cm](c) at (7,4.8){conjecture\\$X\imp b$};
\node[test,text width=2.9cm,minimum height=1.0cm](d) at (7,2.4){verification\\tree or model};
\node[test,text width=2.9cm,minimum height=1.0cm](e) at (3.5,2.4){translation\\$\tau^\star$};
\node[box,text width=2.9cm,minimum height=1.0cm](f) at (0,2.4){evolution\\$R\mapsto R'$};
\node[warn,text width=2.9cm,minimum height=1.0cm](g) at (3.5,0){metatheory\\compare the tests};
\draw[go](a)--(b);\draw[go](b)--(c);\draw[go](c)--(d);
\draw[go](d)--(e);\draw[go](e)--(f);\draw[go](f)--(a);
\draw[go](f)|-(g);\draw[back](g)--(e);
\draw[back](d.east) to[bend right=42]node[note,right]{revise}(c.east);
}
\subsection{Seven functions, with different failure conditions}
\key{Mathematical ontology}
A store identifies a symbol by the signature and version which give it meaning. In particular $h$ in $a\imp h$ and $h$ in $a\Leftrightarrow h$ have different uses. A vocabulary table alone will conflate them. Store the finite dependency relation between assertions and the defining operations of their letters. A path indicates that a change may affect a proof. It does not show that the conclusion becomes false.

\key{Generation of structures}
Given a base $c$, a hidden set $H$ and prescribed old observations, propose an extension. If a maximal extension is desired, use the observations at $P$ and verify Theorem~\ref{t:visibility}. In the negative case the output includes a failed observation. The system can then give up maximality or seek permission to revise that observation. These alternatives have different mathematical meanings.

\key{Discovery of conjectures}
The generator may notice that two predicates are always introduced together. The natural first conjecture is mutual implication. A second, weaker conjecture is equality of introduction conditions on old inputs. They can be separated. On the language $\{a,u,v\}$ take just $a\imp u$ and $a\imp v$. The sets $\{u\}$ and $\{v\}$ separately refute the two implications. The weaker conjecture survives. A useful system records why the two assertions once appeared interchangeable.

\key{Formal verification}
A checker sees the claim with its exact assumptions. For finite implications a topologically ordered list of rule instances suffices. A proof assistant such as Lean, used with a mathematical library \cite{mathlib}, permits statements with much richer dependencies. A translation between the finite checker and a proof assistant would itself require a soundness argument for the encoding.

\key{Translation}
Given the image of each primitive symbol, produce either a certificate of preservation on a basis or a counterexample to Lemma~\ref{l:continuous}. If reflection is needed, lift every old closed set, or give a particular one for which no lift exists. By Proposition~\ref{p:reflect}, these tests do independent work. Translation into a stronger theory can validate every source theorem while obscuring exactly the distinctions an investigator intended to study.

\key{Evolution}
An accepted change creates a new state with an explicit arrow from the old one when such an arrow exists. A deletion can require an arrow in the reverse direction. A simultaneous change may require a span through a common fragment. Every retained proof is associated with the map which transports it, or is checked again against the new rules.

\key{Metamathematical investigation}
The system may propose replacing equivalence by letters with equivalence by conjunctions. Theorem~\ref{t:express} identifies what this proposal buys. The change loses the cost of introducing a named conjunction as an invariant. Recording this loss prevents lower bounds for one representation from being silently claimed for the other.

\subsection{Verification of the verifier in the finite fragment}
Index an ordered list of new letters by $i=1,\dots,\ell$. With each entry give a rule $A_i\imp b_i$ from $R$. Accept if
\begin{equation}\label{e:cert}
       A_i\subseteq X\cup\{b_j:j<i\},\qquad
       b\in X\cup\{b_i:1\le i\le\ell\}.
\end{equation}
The second condition is tested after the list is read. For a negative certificate $F$ require
\begin{equation}
            X\subseteq F,\qquad b\notin F,\qquad F\in\Mod R.
\end{equation}
\begin{proposition}[Totality of the two certificate forms]\label{p:cert}
For every $R,X,b$ exactly one polarity has an accepting certificate. A positive certificate can be chosen with no repeated head and length at most $|V|-|X|$. Verification given rule indices and bit vectors takes at most
\[
 O\left(|V|+\sum_{i=1}^{\ell}(1+|A_i|)\right)
\]
elementary array accesses for the positive form, excluding input validation.
\end{proposition}
\begin{proof}
Induction on the list places every head in any model containing $X$, excluding simultaneous acceptance. When $b\in c_R(X)$, list the letters in order of first appearance in Proposition~\ref{p:chain}, taking one enabling rule per new letter and stopping at $b$. If $b\in X$ use the empty list. Otherwise, when the implication fails, take $F=c_R(X)$. For the bound, maintain a Boolean array initialized by $X$, inspect each cited body and set its head. The final test uses one access.
\end{proof}
The asymmetry between discovering and checking is not guaranteed by this bound. In the finite fragment, a forward search with occurrence lists can be efficient too. The reason to separate roles here is that the proof object can be read by a checker with no access to the strategy which proposed the conjecture.

\subsection{What was verified in December 2026}
Two independent collections of evidence must be kept apart. The Alp\"oge--Anonymous--Claude projects have a common set of 41 targets \cite{check}. The OpenAI families have separate comparator challenges and separate reports. In both cases the target is a formal assertion. The next paragraphs derive some of the mathematical comparisons that make the reports useful. They do not repeat the proofs of the target theorems.

In a release dated December 19 the same collection adds family 386, whose scope document lists six comparator statements \cite{scope386}: the rank equality for every elliptic curve over the rationals, the finiteness of the Tate--Shafarevich group for elliptic curves over the rationals and for abelian varieties over number fields, the full Birch--Swinnerton-Dyer formula together with that finiteness over global function fields, and the divisor Tate statement in dimension at most two over a finite field with rational coefficients and with integral coefficients. The elliptic Riemann hypothesis is proved inside the rank argument, and the extension to higher symmetric powers and the general Tate statement lie outside the stated scope. The main manuscript states the rank equality alone and leaves the leading coefficient undetermined in general \cite{bsd386}.

\key{Analytic continuation}
Write $\zeta^{\rm ser}_K$ for the Dedekind series on $\Re s>1$. The published Alp\"oge statement for a number field $K$ in the specified Lean universe asks for an entire function $Z$ satisfying
\begin{align}
 Z(s)&=(s-1)\zeta^{\rm ser}_K(s) &&(\Re s>1),\label{e:aac}\\
 Z(s)=0,\quad \Re s>0&\ \Longrightarrow\ \Re s=\tfrac12 .
\end{align}
Both formulas are statements about the same function. It is important that the series is used only on the indicated domain. A second formulation quantifies over functions $L$ holomorphic off $1$ agreeing with the series on the same half-plane, and concerns their zeros in the open strip.

\begin{proposition}[The continuation comparison]\label{p:erh}
For a given field, the first assertion implies the second. It also supplies an example of the continuation required in the second assertion.
\end{proposition}
\begin{proof}
On $\Cx\setminus\{1\}$ the quotient $Z(s)/(s-1)$ is holomorphic and agrees with the series. For any proposed $L$, the difference $(s-1)L(s)-Z(s)$ is holomorphic on the connected punctured plane and vanishes on a nonempty open subset. The identity theorem gives equality throughout. Inside the strip the factor $s-1$ is nonzero, so the conclusion follows. A value assigned at the excluded point is immaterial.
\end{proof}
For $K=\Q$ the nonzero integral ideals are $n\Z$ with norm $n$, so this gives the usual assertion about zeros of the Riemann zeta function in the strip. The comparison does not go backwards without further input about the pole and the boundary. The published Lean bridge \cite{bridges} uses $K$ in \texttt{Type}. It proves an implication in that universe. The OpenAI report \cite{erh} lists successful checks on the ERH and Hecke--Artin challenges. Their stated scopes include more than the comparison just proved \cite{scope384}.

\key{The arithmetic of an explicit constant}
Put $\rad(m)=\prod_{p\mid m}p$ for $m>0$, with $p$ prime. Write $T_0(x)=x$ and $T_{i+1}(x)=2^{T_i(x)}$. The rational integer target in \cite{aac} has the shape
\begin{equation}\label{e:abc}
 c\le T_3(12n+90)\,\rad(abc)^{1+1/(n+1)}
                  \qquad(n\in\N),
\end{equation}
for $a,b>0$, $\gcd(a,b)=1$, $a+b=c$. Here $\N$ includes zero. The symbol $c$ in this paragraph denotes an integer.

\begin{proposition}[Two changes of quantifier]\label{p:abc}
Assume~\eqref{e:abc}. For each $\varepsilon>0$ there is a strict bound $c<K_\varepsilon\rad(abc)^{1+\varepsilon}$. Moreover only finitely many triples as above satisfy $c>\rad(abc)^{1+\varepsilon}$.
\end{proposition}
\begin{proof}
Choose $n$ with $\delta=1/(n+1)<\varepsilon$ and write $B=T_3(12n+90)$, $r=\rad(abc)$. Since $r\ge1$, $K_\varepsilon=B+1$ suffices. On an exceptional triple,
\[
 r^{\varepsilon-\delta}< B,\qquad
 c\le B r^{1+\delta}< B^{(1+\varepsilon)/(\varepsilon-\delta)}.
\]
There are finitely many positive decompositions of each bounded positive integer. Coprimality of $a,b$ implies coprimality with $a+b$, so the usual pairwise formulation is included.
\end{proof}
The strict inequality between exponents does real work. Choosing the same exponent and simply discarding the multiplicative constant would leave a gap. This is an example of mathematical reasoning required even after one formal target has been accepted. The MIT bridges \cite{bridges} include the constant, finiteness and quality versions.

\key{Heights on a marked line}
For a primitive pair $(a,c)$ representing $[a:c]$ put $b=c-a>0$ and $a>0$. On the line marked at $0,1,\infty$ the three contacts modulo a prime $p$ are detected by
\[
                  p\mid a,\qquad p\mid c-a,\qquad p\mid c.
\]
No two can occur since the pair is primitive. The truncated sum of logarithmic contacts is therefore exactly
\begin{equation}
                   \sum_{p\mid abc}\log p=\log\rad(abc).
\end{equation}
The naive logarithmic height is $\log c$. If one is given an inequality
\[
             (1-\eta)\log c\le \log\rad(abc)+B_\eta
\]
with $0<\eta<1$, then exponentiation gives the $abc$ form on its domain with $\varepsilon=\eta/(1-\eta)$. A finite exceptional set of rational points can be absorbed by taking the maximum of finitely many ratios, since a positive primitive pair for a rational point is unique. This calculation explains the role of truncation. An untruncated count gives $\log(abc)$ and supplies no such control on repeated factors.

The Vojta target of the first collection is listed as statement 39 \cite{check}. Its kernel check passed. In the second collection the formal scope distinguishes bounded degree, effectivity and relative statements \cite{scope383}. Sutherland's report \cite{vojta} records acceptance by the kernels and a rejection of all three challenges by \texttt{lake comparator} v4.36.0. The report traces the mismatch to proofs of auxiliary propositions. In the separate $abc$ report \cite{abc}, the classical, effective and sharp higher challenges pass every listed check. The four-term minimal-exception challenge has comparator failures. Calling all of these outcomes one Boolean verdict would erase precisely the information a researcher needs when deciding what to use.

\subsection{Schanuel's statement and the choice of independent generators}
The complex rank formulation in \cite{scope382} is
\begin{equation}\label{e:sch}
 \trdeg_{\Q}\Q(z_1,\dots,z_m,e^{z_1},\dots,e^{z_m})
        \ge \dim_{\Q}\operatorname{span}_{\Q}\{z_1,\ldots,z_m\}.
\end{equation}
The named Schanuel challenge uses an independent family. The row for that challenge in \cite{sch} records that every check passes. The page-wide status in the snapshot still reads as running. These are distinct pieces of metadata.
\begin{lemma}\label{l:sch}
The assertion for rationally independent finite families is equivalent to~\eqref{e:sch}. For a rational basis chosen among the entries, adjoining all remaining entries and exponentials gives an algebraic extension of the field for that basis.
\end{lemma}
\begin{proof}
Apply the independent case to a maximal independent subtuple $w_1,\dots,w_r$. For each other entry choose integers $N>0,m_i$ with $Nz=\sum_i m_i w_i$. Then $z$ is already in the field and
\[
                   (e^z)^N=\prod_i(e^{w_i})^{m_i}.
\]
Negative powers make sense because exponentials are nonzero. Each omitted exponential is algebraic, so the transcendence degree remains the same. The reverse follows by taking a tuple of full rational rank. For rank zero all entries are zero.
\end{proof}
For $1,i\pi$ the rational rank is two by real and imaginary parts. Since $e^{i\pi}=-1$ and $i$ is algebraic, the rank inequality entails algebraic independence of $e$ and $\pi$. The implication is a short piece of ordinary mathematics. The provenance of the rank inequality is a much larger question.

\subsection{The tensor example as a change of unit}
The manuscript \emph{Arithmetic tensor geometry} in \cite{release} attaches a cost to an index of size $m$ shared among sites $S$ in a Euclidean plane. In the notation of the present discussion it is
\begin{equation}
              w(S,m)=\tfrac12\operatorname{per}(\operatorname{conv}S)
                                   \log_2 m .
\end{equation}
Use twice the length for a segment. Then a two-site wire has cost its length times $\log_2 m$, and a bit shared at the three vertices of a unit equilateral triangle has cost $3/2$. The arithmetic estimates in the release involve subtle approximation conditions. A planar computation alone cannot prove them. In particular the scope document \cite{scope382} expressly excludes the general tensor bounds from the comparator statements.

One elementary property already bears on the choice of cost. For a finite planar set put $e_\theta=(\cos\theta,\sin\theta)$ and
\[
       b_S(\theta)=\max_{s\in S}\ip{s}{e_\theta}
                       -\min_{s\in S}\ip{s}{e_\theta}.
\]
\begin{lemma}[Directional accounting]\label{l:per}
For a nonempty finite $S$ one has
\[
            w(S,m)=\tfrac12\log_2 m\int_0^\pi b_S(\theta)\,\dd\theta .
\]
\end{lemma}
\begin{proof}
Around the boundary of the convex polygon the projected coordinate increases from minimum to maximum and returns, monotonically on the two arcs, allowing constant edges. Its total variation is twice the width. If $v_i$ are oriented boundary edges, this gives $2b_S(\theta)=\sum_i|\ip{v_i}{e_\theta}|$. Integration of an absolute cosine over a half-turn gives two. Hence the integral of the width is the perimeter. Traversing a segment twice gives the same formula. Both sides vanish at one point.
\end{proof}
Changing from a count of indices to an integral of directional widths creates a family of possible local tests. If two finite collections have respective total weighted widths $B_1,B_2$ with $B_1\ge B_2$ pointwise, integration gives the inequality of total costs. Equality of costs under that dominance forces equality of widths by continuity. Equal costs alone leave directional information undetermined, as perpendicular unit segments show.

Here the lesson for concept formation is precise. A scalar score can be a consequence of a stronger family of comparisons which is itself more portable to new problems. An investigator who archives only the final inequality loses the opportunity to use the directional inequalities after a change of geometry. We will encounter the same issue for a scalar assigned to mathematical creativity.

\subsection{Returning a result to the next investigation}
Consider what a system should learn from the comparisons above. From the continuation argument it can extract an instruction to record domains and removable factors. From the explicit arithmetic estimate it can learn to leave slack between exponents. From the exponential argument it can extract the test of clearing denominators before passing between rational span and algebraic dependence. Each instruction has a precise failure mode. Analytic continuation requires connectedness, the exceptional set estimate requires positive exponent slack, and negative powers require units.

A useful entry in a knowledge system is a statement with the conditions under which it can be re-instantiated. A pattern observed in a proof is initially a conjecture about those conditions. It enters the mathematical record as a rule only when the generalization has its own proof. This is the point at which a discovery becomes an input to further discovery.

\section{Dynamics of mathematical theories}\label{s:dynamics}

\subsection{Choosing a state variable}
Let $T=(O,R,A,P_{\rm inf})$ record objects, relations, axioms and proof rules. A transition of $T$ may change any component. To make a law of evolution one must say what a state remembers. A change of axioms can leave the totality of consequences fixed and shorten all proofs of a certain form. A change of language can preserve the models and change the size of a generating set. These two changes are stationary in different state spaces.

We write $T_0\xto{\Phi_1}T_1\xto{\Phi_2}T_2\to\cdots$ for such changes. Each arrow must specify a map on observables or explain why one cannot be defined. We study four changes of viewpoint. Passing from a problem to a theory replaces a single query by its behaviour under a family of contexts. Passing from an object to a process retains intermediate states. Passing from a universal property to a principle of generation asks whether solutions chosen at separate stages compose. Finally, allowing the axioms to vary requires a law for transporting the previous evidence. The third step has an unconditional composition law for extremal extensions of our finite model. The others require a choice of context, cost or certification.

\begin{definition}
A conservative tower consists of inclusions $V_0\subseteq V_1\subseteq\cdots$ and closures $c_i$ on $V_i$ with $\res_{V_i}c_{i+1}=c_i$. A step is extremal when $c_{i+1}$ is maximal among extensions of $c_i$ on $V_{i+1}$. A tower is globally extremal when every composite is extremal.
\end{definition}
The equality of restrictions makes every old consequence permanent, but says nothing about permanence of an old explanation. In particular a proof in the large language may use an intermediate lemma whose statement does not descend.

\subsection{Composition of extremal steps}
Take $W=V\sqcup H$ and $Z=W\sqcup K$. If $d=d_\lambda$ on $W$, identify $P(d)$ with $P(c)$ via $\iota_\lambda(p)=m_p$. A second extremal extension $e$ is specified by $\mu:P(d)\to\Pow(K)$. Consider
\begin{equation}\label{e:compose}
        (\lambda\star\mu)(p)=\lambda(p)\sqcup\mu(\iota_\lambda(p)).
\end{equation}
\begin{theorem}[Factorization along a vocabulary]\label{t:composition}
Let $e$ be conservative over $c$ and $d=\res_W e$. Then $e$ is extremal over $c$ exactly when $d$ is extremal over $c$ and $e$ is extremal over $d$. In this case the labels of $e$ over $c$ are~\eqref{e:compose}. The rule is associative after the canonical identification of disjoint unions.
\end{theorem}
\begin{proof}
If both steps are extremal, the irreducibles of $d$ are $\iota_\lambda(p)$, and those of $e$ are
\[
               \iota_\lambda(p)\sqcup\mu(\iota_\lambda(p)).
\]
These generate precisely the models for the increasing label~\eqref{e:compose}, giving extremality of $e$ over $c$.

Conversely suppose $e$ has labels $\nu$ over $c$. Projection to $W$ commutes with intersections including the empty one, with top changed to $W$. It sends the generators to $p\sqcup(\nu(p)\cap H)$. By the projection lemma $d$ is their generated theory, so is extremal. Any proper strengthening over $d$ would, by iterated restriction, be a proper strengthening over $c$. This proves the second step extremal. Its labels are recovered by taking the $K$-parts of the original generators. For three steps the formula appends the same three coordinate blocks to each $p$ independently of association.
\end{proof}
\reading{Restriction splits an extremal extension at every intermediate alphabet. Horizontal arrows track the unique lifts of an irreducible.}{
\node[box,text width=3.3cm,minimum height=0.8cm](a) at (0,2.2){$c$ on $V$};\node[box,text width=3.3cm,minimum height=0.8cm](b) at (4.2,2.2){$d$ on $W$};
\node[box,text width=3.3cm,minimum height=0.8cm](c) at (8.4,2.2){$e$ on $Z$};
\node[test,text width=3.3cm,minimum height=0.8cm](d) at (0,0){$p$};\node[test,text width=3.3cm,minimum height=0.8cm](e) at (4.2,0){$m_p$};
\node[test,text width=3.3cm,minimum height=0.8cm](f) at (8.4,0){$m_p\sqcup\mu(m_p)$};
\draw[go](c)--node[note,above]{$\res_W$}(b);
\draw[go](b)--node[note,above]{$\res_V$}(a);
\foreach \i/\j in {d/a,e/b,f/c}{\draw[ink,dotted,thick](\i)--(\j);}
\draw[go](d)--node[note,above]{$\iota_\lambda$}(e);
\draw[go](e)--node[note,above]{$\iota_\mu$}(f);
}
\begin{corollary}[Independent assignment of labels]\label{c:increment}
For a fixed base $c$, compatible extremal assignments on pairwise disjoint blocks $H_i$ have a unique extremal amalgam on their union, for a finite family of blocks. The assignment on a block means its extension over the original base.
\end{corollary}
\begin{proof}
Take the union of the labels in each coordinate. Projection gives the prescribed labels on every block. They determine the full label uniquely.
\end{proof}
The uniqueness here concerns maximal theories. It would be false if one simply asked for any conservative theory realizing the prescribed restrictions. Even maximal block restrictions can leave implications across the blocks unspecified.

\subsection{The rule for a union of presentations}
In a fixed maximal amalgam a conjunction of two hidden assumptions can yield an old fact invisible from each alone. Example~\ref{x:diamond} gives such a conclusion $u,v\imp a$. If one takes the union of the entire theories on the blocks $\{u\}$ and $\{v\}$, the set $\{u,v\}$ is a model. Its two projections are closed by~\eqref{e:filter}. The union therefore fails to prove the joint implication.

There is a canonical weakest amalgam in this setting. Let $W_i=V\sqcup H_i$ for $i=1,2$ and $\D_i=\Fix d_i$. Define the family
\begin{equation}\label{e:pull}
 \D_1\times_\F\D_2=
 \{D_1\cup D_2:D_i\in\D_i,\ D_1\cap V=D_2\cap V\}.
\end{equation}
\begin{proposition}[Free amalgamation over a shared theory]\label{p:free}
If the $H_i$ are disjoint and both restrictions are $c$, the family~\eqref{e:pull} is the model family of the union of the presentations, and this is the least theory with those two restrictions. If both block extensions are extremal, all theories with the given restrictions form an interval with upper endpoint the unique extremal amalgam.
\end{proposition}
\begin{proof}
An enlarged set is a model of the union exactly when each projection is a model of the corresponding block. Every $D_1$ lifts since its old projection has a lift on the second block, and conversely. Every other amalgam has all models in this family. In the extremal case take any amalgam and strengthen it maximally over $c$, possible by finiteness. Its restrictions can only strengthen the maximal block theories while staying conservative, so are unchanged. Corollary~\ref{c:increment} identifies the upper endpoint. Every intermediate theory has those restrictions by monotonicity.
\end{proof}
\begin{example}[Joint conclusion without a local proof]
In Example~\ref{x:diamond} the models above $\blank$ in the first block are $\blank,\{u\}$, and in the second $\blank,\{v\}$. The free amalgam has four lifts above $\blank$. The maximal amalgam has three, obtained as intersections over $\{a,b,c\}$, $\{a,b\}$ and $\{a,c\}$ respectively, with the intersection over $\{b,c\}$ duplicating the empty lift. Its missing fourth model is $\{u,v\}$. There is just one lift above each singleton and above $V$. Thus in this instance the interval contains precisely two theories.
\end{example}

\subsection{A criterion for the two amalgams to agree}
For each $F\in\F$ let
\[
 \mathcal S_F=\{S\subseteq P:\bigcap_{p\in S}p=F\},\qquad
 L_i(S)=\bigcap_{p\in S}\lambda_i(p).
\]
Images of the maps $L_i$ describe precisely the allowable hidden values above $F$. Joint images need not be products of images. We obtain a way of testing the discrepancy without enumerating rules.

\begin{theorem}[Simultaneous realization]\label{t:joint}
For extremal block extensions, the number of models lost in passing from the free to the maximal amalgam is
\begin{equation}\label{e:delta}
 \sum_{F\in\F}\left(
 |L_1(\mathcal S_F)|\,|L_2(\mathcal S_F)|
       - |(L_1,L_2)(\mathcal S_F)|\right).
\end{equation}
The loss vanishes precisely when for each $F$ any two prescribed attainable hidden values can be realized by the same representing subset of $P$.
\end{theorem}
\begin{proof}
Partition the free family by its projection. Over $F$ the two block choices are independent by~\eqref{e:pull}. In the extremal theory each model is the intersection of the joint lifts for one subset $S$, so the choices are its joint image. Each joint image is contained in the product. All differences are nonnegative and vanish precisely under the assertion.
\end{proof}
There is an efficient membership test for a given pair $Y_i\in L_i(\mathcal S_F)$. Put
\[
 B=\{p\in P:F\subseteq p,\ Y_i\subseteq\lambda_i(p)\ (i=1,2)\}.
\]
Any realizing subset lies in $B$. Hence the pair occurs exactly when
\begin{equation}
        \bigcap_{p\in B}p=F,\qquad L_i(B)=Y_i\quad(i=1,2).
\end{equation}
Necessity follows by sandwiching the intersection over $B$ between the prescribed values and the intersection over the realizing subset. For sufficiency use $B$. A missing joint lift is thereby certified by a single excess coordinate.

\subsection{A distributivity threshold}
A finite lattice is called distributive when its meet and join distribute over one another. In $\F$ meet is intersection and join is closure of union. Every $p\in P$ in a distributive lattice is meet-prime in the sense
\[
                F\cap G\subseteq p\ \Longrightarrow\
                F\subseteq p\ \text{or}\ G\subseteq p .
\]
Indeed $(F\vee p)\cap(G\vee p)=(F\cap G)\vee p=p$. Irreducibility forces one factor to be $p$.

\begin{theorem}[Detection of distributivity by concept formation]\label{t:dist}
For a finite model lattice $\F$ the following are equivalent.
\begin{enumerate}
\item $\F$ is distributive.
\item Every extremal extension by one letter has a unique lift of every old model.
\item Every extremal extension by a finite alphabet has that property.
\item For every pair of disjoint one-letter extremal extensions the free and extremal amalgams agree.
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose (1). Given $F=\bigcap_{p\in S}p$, every $q\in P$ above $F$ lies above some $p\in S$ by meet-primality, with the empty case vacuous. Thus
\[
             \bigcap_{p\in S}\lambda(p)
                    =\bigcap_{q\in P,\ F\subseteq q}\lambda(q)
\]
for every increasing label. The hidden part of a lift is forced by $F$. This gives (3), hence (2), and also (4) by~\eqref{e:delta}.

If (2) fails, take two new names for the very same one-letter label. In the maximal amalgam the two bits agree above every model because the same intersection was used. At a model with two lifts the free amalgam admits disagreement. This proves (4) implies (2).

It remains to derive (1) from (2). If $q\in P$ fails meet-primality, choose $F,G$ with $F\cap G\subseteq q$ but neither contained in $q$. Give the new letter to $p$ exactly when $p\not\subseteq q$. This is increasing. Represent $F,G$ separately by~\eqref{e:mi}. All their representing irreducibles carry the letter. Intersecting these lifts gives a lift of $F\cap G$ with the letter. Adding $q$ as a factor yields another lift without it, contradicting (2).

Thus every irreducible is prime. The map
\[
             F\longmapsto\{p\in P:F\not\subseteq p\}
\]
is injective by~\eqref{e:mi}. It preserves meets by primality and joins by the defining property of a join. It embeds $\F$ in a power set lattice, giving distributivity.
\end{proof}
The theorem uses no name for a special nondistributive sublattice. It produces, from a single failed prime law, a new predicate which detects the failure in a comparison of two ways of developing a theory. Duplicating an invented concept is a mathematically informative operation.

\subsection{An independent calculation in a pentagon}
Let
\[
 \F=\{\blank,\{a\},\{a,b\},\{z\},\{a,b,z\}\}.
\]
The proper irreducibles are $p=\{a\}<q=\{a,b\}$ and $r=\{z\}$. Give one letter to $q,r$ alone. Above $\blank$ the representing sets $\{p,r\}$ and $\{q,r\}$ give different hidden bits. The new implications include $a,h\imp b$ but $a$ alone implies neither $h$ nor $b$. Copy the construction with $k$ distinct letters. Each free lift above $\blank$ can choose an arbitrary bit string while the extremal lift must choose a constant string. Each other old model has a unique lift. Thus the missing number is
\begin{equation}
                         2^k-2\qquad(k\ge1).
\end{equation}
The comparison at a single old model has amplified a difference in the law of composition into an exponential disagreement. The extra letters are indistinguishable on every old input. If they are equated using the rule of mutual implication, the extremal presentation identifies them correctly and the free presentation loses information.

\reading{The pentagon with an increasing one-letter label. Darker nodes carry the new letter among the irreducibles. The two indicated meets have the same old projection.}{
\node[point](z) at (1.8,0){$0$};
\node[point](p) at (0,1.4){$p$};
\node[point,fill=lake!20](q) at (0,2.9){$q$};
\node[point,fill=lake!20](r) at (3.6,2.15){$r$};
\node[point](t) at (1.8,4.0){$1$};
\foreach \a/\b in {z/p,p/q,q/t,z/r,r/t}{\draw[ink](\a)--(\b);}
\node[test,text width=2.6cm,minimum height=1.0cm] at (6.9,2.85){$q\wedge r=0$\\bit $1$};
\node[box,text width=2.6cm,minimum height=1.0cm] at (6.9,1.1){$p\wedge r=0$\\bit $0$};
}

\subsection{Arbitrary length and a finite-character limit}
Return to a conservative tower of finite alphabets with union $V_\infty$. Put
\begin{equation}
 c_\infty(X)=
 \{x:\exists i,\ x\in c_i(X\cap V_i)\}.
\end{equation}
\begin{proposition}\label{p:limit}
The map $c_\infty$ is a closure with finite character. It is the unique closure of finite character restricting to each $c_i$, and the least closure with those restrictions.
\end{proposition}
\begin{proof}
Extensivity follows from exhaustion and monotonicity from that of every $c_i$. The terms in the union increase by conservativity. If $x\in c_i(c_\infty(X)\cap V_i)$, the finite set of premises in this expression is contained in $c_j(X\cap V_j)$ for some common $j\ge i$. Monotonicity and idempotence at $j$ put $x$ in $c_\infty(X)$. The construction uses only finite premises and restriction to each stage follows by conservativity.

Any other extension dominates each term in the union. For finite $A$ and an individual output letter $x$, take a stage containing both. The restrictions determine whether $x$ follows from $A$. Finite character therefore forces equality.
\end{proof}
On $\{z,x_0,x_1,\ldots\}$ take identity closures on every finite stage. The infinitary rule requiring all the $x_i$ to infer $z$ gives another extension. It agrees on every finite experiment. A limiting principle is indispensable.

For an extremal tower over a finite base one can also keep fixed the original finite poset $P$. Each new letter has a fixed up-set there. Intersect the resulting finitely many infinite rows to define $\hat c$. It has the correct finite restrictions. Moreover if an output $x$ follows from $X$, each row missing $x$ must miss an element of $X$. Select one such element per row. These finitely many elements already suffice. Hence $\hat c=c_\infty$ by the proposition. No extra compactness theorem is needed.

\subsection{The scope of evolution here}
For a fixed vocabulary, adding sound shortcuts can improve derivations but leaves the semantic state unchanged. Adding genuine axioms moves upwards in a finite lattice until no further change is possible. Enlarging the vocabulary admits infinite towers, yet an extremal tower over a finite base never changes the number or order of decisive tests. At most $2^{|P|}$ different membership patterns can occur among its letters. Eventually every additional letter in an infinite tower repeats an existing pattern, apart from a finite number of first occurrences.

This is a limitation on the creative potential of the rule of maximal conservation. A machine which always selects the strongest permitted extension may exhaust its supply of distinct concepts even though it can continue issuing definitions forever. To exceed that bound one can retain alternative lifts, change the observations, or change the underlying notion of theory. Part II will distinguish such decisions from the mere selection of another proof. The next question is how to recognize the loss of alternatives while it is happening.

\subsection{A growth law for repeated comparisons}\label{s:copies}
The pentagon calculation has a general form. It measures the price of delaying a decision to identify several independently named copies of a concept. Start with an extremal extension $d$ by a block $H$. Write
\[
       b(F)=|\{D\in\Fix d:D\cap V=F\}|,\qquad
       b_\ast=\max_{F\in\F} b(F).
\]
Introduce $k\ge1$ disjoint copies of the block, each with the same interpretation over $V$. Let $N_k$ and $M_k$ denote the number of models of the free and extremal amalgams respectively.
\begin{theorem}[Repetition and reconstruction]\label{t:copies}
For a finite base,
\begin{align}
 N_k&=\sum_{F\in\F} b(F)^k,&
 M_k&=\sum_{F\in\F} b(F),\\
 \lim_{k\longrightarrow\infty}\frac{\log N_k}{k}&=\log b_\ast .
\end{align}
The base size $m=|\F|$ and the first $m$ numbers $N_1,\ldots,N_m$ determine the multiset of fibre sizes $b(F)$ with multiplicities.
\end{theorem}
\begin{proof}
An old model $F$ admits an arbitrary independent lift in each free block. In the extremal amalgam each model is the intersection of a single selection of rows copied into every block. All its hidden parts are identical after removing the block name. Every original lift occurs this way. This proves the two counting formulas. The inequalities
\[
                  b_\ast^k\le N_k\le m b_\ast^k
\]
give the limit. For reconstruction form
\[
 Q(t)=\prod_{F\in\F}(1-b(F)t)=\sum_{j=0}^m q_jt^j .
\]
Formal logarithmic differentiation at zero gives
\[
              -tQ'(t)=Q(t)\sum_{k\ge1}N_kt^k .
\]
Thus $q_0=1$ and $jq_j=-\sum_{k=1}^j N_k q_{j-k}$ for $1\le j\le m$. This determines the polynomial over the rationals. Its reciprocal roots recover the asserted multiset.
\end{proof}

In the one-letter case there are only two possible lift counts, one and two. Let $a$ be the number of double fibres. The formula reduces to
\begin{equation}\label{e:repetition}
             N_k=m+a(2^k-1),\qquad N_k-M_k=a(2^k-2).
\end{equation}
One can therefore determine $a$ from a single count. The positions of the double fibres need not be determined. For example take two independent copies of the three-atom lattice and form their product. Apply the same one-letter extension to either factor, pulling it back along the corresponding coordinate. The two count sequences agree by interchanging coordinates, but their double fibres occupy different labelled positions. We spell out the lifting argument to make clear that these examples are still extremal.

\begin{lemma}[Extension of a factor]\label{l:product}
Let $L_1,L_2$ be finite model lattices on disjoint alphabets with tops $1_1,1_2$. In their product the irreducibles are
\[
       (P_1\times\{1_2\})\cup(\{1_1\}\times P_2).
\]
If $d_1$ is extremal over the first factor, the direct product of $d_1$ and the unchanged second theory is extremal over the product, with lift counts $b(F_1,F_2)=b_1(F_1)$.
\end{lemma}
\begin{proof}
An element with both coordinates proper is the meet of its two strictly larger coordinate projections with the other coordinate set to the top. An element with one top coordinate is irreducible precisely when the other coordinate is. Apply the same argument to the product with $d_1$. Its irreducibles are the prescribed lifts of the first group and the lifts carrying all hidden letters in the second. There are no comparisons across the groups, so the labelling is increasing. Theorem~\ref{t:ext} proves extremality and direct counting proves the last assertion.
\end{proof}

\subsection{A local formula for ambiguous old models}
The preceding growth rate can be localized without constructing a single enlarged model. For one letter let $U\subseteq P$ be the up-set of irreducibles carrying it. The smallest and largest intersections of concern are
\begin{align}
 J_F&=\{p\in P:F\subseteq p\},\\
 t_U(F)&=\bigcap_{p\in U\cap J_F}p.
\end{align}
A lift without $h$ exists if and only if $J_F\not\subseteq U$. A lift with $h$ exists if and only if $t_U(F)=F$. For the second assertion it is necessary that a subfamily of $U\cap J_F$ have intersection $F$. Taking the entire indexing set then gives equality, and the converse uses that same set. Consequently
\begin{equation}
       a(U)=\sum_{F\in\F}
         \one_{\{J_F\not\subseteq U\}}\,\one_{\{t_U(F)=F\}} .
\end{equation}

\begin{proposition}[Where ambiguity can be created]\label{p:local}
An old member $F$ admits two lifts in some one-letter extremal extension if and only if there is a $q\in J_F$ with
\begin{equation}\label{e:drop}
                F=\bigcap_{p\in J_F\setminus\downarrow q}p .
\end{equation}
In this event $U=P\setminus\downarrow q$ is a realizing label.
\end{proposition}
\begin{proof}
If a lift missing the letter exists, choose $q\in J_F\setminus U$. Upward closure implies $U\subseteq P\setminus\downarrow q$. The existence of the other lift gives $t_U(F)=F$, so enlarging the indexing set as in~\eqref{e:drop} leaves the intersection unchanged. Conversely the indicated label puts $q$ outside $U$ and realizes the required intersection.
\end{proof}
One need test only minimal $q$ in $J_F$. If $q'\le q$ is also in $J_F$, removing $\downarrow q'$ instead of $\downarrow q$ retains at least as many factors and the intersection stays $F$. In a distributive lattice all the tests fail, as each $q$ is meet-prime. In a lattice with a failed test one obtains a law of exponential growth by repeating a single label specifically adapted to the defect. This links the size of a space of possibilities to a local failure of a lattice identity.

\reading{Repeated copies of the pentagon extension. The free counts are $4+2^k$ and the extremal counts are six. Heights are plotted on a binary logarithmic scale.}{
\draw[go](0,0)--(8.65,0)node[right]{$k$};
\draw[go](0,0)--(0,4.7)node[above]{$\log_2 N$};
\foreach \j in {1,2,3,4,5,6,7,8}{\draw[ink](\j,0)--++(0,-.10)node[below,font=\footnotesize]{$\j$};}
\foreach \j in {2,4,6,8}{\draw[ink!20](0,.5*\j)--(8,.5*\j);\node[anchor=east,font=\footnotesize] at (0,.5*\j){$\j$};}
\draw[lake,very thick] plot coordinates {(1,1.29248)(2,1.5)(3,1.79248)(4,2.16096)(5,2.58496)(6,3.04373)(7,3.52220)(8,4.01118)};
\draw[rust,thick,dashed](1,1.29248)--(8,1.29248);
\foreach \x/\y in {1/1.29248,2/1.5,3/1.79248,4/2.16096,5/2.58496,6/3.04373,7/3.52220,8/4.01118}{\fill[lake](\x,\y) circle(2pt);}
\node[note,text=lake,anchor=west] at (1.25,3.35){independent lifts};
\node[note,text=rust,anchor=west] at (5.95,.95){common lift};
}

\section{Agency and generative depth}\label{s:agency}
\subsection{Three judgements}
Suppose that an investigator receives an enormous formal proof of a claim whose informal meaning she understands. She may have good grounds to accept the derivation and poor grounds to predict which of its lemmas will matter ten years later. Suppose instead that she receives a one-line definition which makes several older proofs transparent. She may recognize its explanatory value before knowing whether it leads to a single new theorem.

We distinguish correctness, understandability and generativity. The first is relative to a statement, rules and accepted premises. The second is a relation between an argument and an audience, including what the audience already knows how to use. The third concerns a collection of possible future investigations. A definition of the third which depends only on the present set of consequences risks eliminating the very phenomenon it seeks to measure.

For instance choose a theory on $n$ letters where the empty set implies everything. Every positive question is answered affirmatively. It has one model, no proper irreducible and exactly one maximal extension by any given alphabet. This limit of deductive abundance is a limit of poverty for the particular kind of variation studied in Section~\ref{s:geometry}. At the opposite extreme the identity closure proves no nontrivial implications but has $2^{nk}$ maximal extensions by $k$ letters. Neither example recommends an ordering of actual mathematical achievements. Together they rule out using the sheer cardinality of the theorem set as a substitute for an analysis of possible extensions.

\subsection{A relative depth}
Fix a collection of permitted one-step moves on states $\Omega$, an observation $q$ and an integer horizon $r$. A path of length at most $r$ from $s$ is a sequence of legal moves. Define
\begin{align}
 \mathcal R_r(s)&=\{q(t):s\xto{\le r} t\},\\
 D_r(s)&=\log_2|\mathcal R_r(s)|,\label{e:depth}\\
 \delta_s(y)&=\min\{r:y\in\mathcal R_r(s)\}.
\end{align}
We use finite branching and include the empty path. An unreachable value has infinite distance. The sequence of sizes and the individual distances express different judgements. One asks about the range of possible destinations. The other asks about the difficulty of reaching a particular one.

\begin{proposition}[Sensitivity to observation]\label{p:sense}
If $q'=u q$, then $D'_r(s)\le D_r(s)$ and
\[
 \delta'_s(z)=\min_{u(y)=z}\delta_s(y).
\]
If fibres of $u$ on the reachable observations have size at most $M$, then
\[
                D_r(s)-\log_2 M\le D'_r(s).
\]
All bounds are sharp.
\end{proposition}
\begin{proof}
The new reachable set is the direct image of the old one. Its fibres are nonempty of size at most $M$ on the image. The distance formula follows by taking the union of the sets of lengths. Equality on the right is obtained with an injection, and equality on the left when all fibres have exactly $M$ elements. These examples are realized by a finite rooted star with suitably labelled vertices, including the root among the labels.
\end{proof}

Take as a move an extremal extension by the next named letter in a fixed list. For the moment observe the entire resulting closure, including the alphabet. By Theorem~\ref{t:composition} there are $j(P)^i$ different states at exactly step $i$, and hence
\begin{equation}
 |\mathcal R_r|=
 \begin{cases}
 r+1,&j(P)=1,\\[2mm]
 (j(P)^{r+1}-1)/(j(P)-1),&j(P)>1.
 \end{cases}
\end{equation}
Under the single observation of the old restriction all these states collapse to one. If we forget only the names of added letters, the number at step $i$ changes to
\begin{equation}\label{e:multisets}
                       \binom{i+j(P)-1}{j(P)-1}.
\end{equation}
Indeed the labels of the added letters form a multiset of up-sets on the fixed poset. Two ordered lists lie in the same orbit exactly when they have the same multiplicities. The usual stars and bars bijection gives the coefficient. Summing through $r$ gives $\binom{r+j(P)}{j(P)}$ by Pascal's identity.

\begin{corollary}\label{auto:I:1}
When $j(P)>1$, the limit of $D_r/r$ is $\log_2 j(P)$ for named additions and zero for unnamed additions.
\end{corollary}
\begin{proof}
The named sum lies between $j(P)^r$ and $(r+1)j(P)^r$. In the unnamed case the binomial coefficient is at most $(r+j(P))^{j(P)}$ for fixed $P$. Take logarithms and divide by $r$.
\end{proof}
An exponential rate of concept production has disappeared on forgetting arbitrary names. The calculation suggests a strong test for any proposed measure of creative capacity. Demand an account of the group acting on the states and compute the effect of quotienting by it.

\subsection{After duplicates have been removed}
A further observer identifies letters which imply one another. For an extremal theory, give an old letter $x$ the support
\[
               S_x=\{p\in P:x\in p\}
\]
and a new letter $h$ the support $S_h=\{p:h\in\lambda(p)\}$. All supports are up-sets. The following rule is useful even for a conjunction:
\begin{equation}\label{e:support}
         A\imp b\text{ holds}\quad\Longleftrightarrow\quad
                     \bigcap_{x\in A}S_x\subseteq S_b.
\end{equation}
Indeed each generator containing every premise must contain $b$, and all models are intersections of generators. Thus single letters are equivalent exactly when their supports agree.

Let $m$ be the number of up-sets of $P$ not already represented by an old letter. Observe only the set of new supports, removing repetitions and ignoring copies of old letters. At horizon $r$ the exact number of observations is
\begin{equation}
                         \sum_{k=0}^{\min(m,r)}\binom{m}{k}.
\end{equation}
Every subset counted can be produced by assigning its members one per step. The visible range now stops growing at $r=m$. Even infinitely many future stages cannot change the answer.

For the identity closure on $n\ge1$ letters the supports of the old letters are distinct, so $m=2^n-n$. Every up-set in this case is an intersection of old supports. Thus if one allows definitions by finite conjunctions, every one of the allegedly novel supports was expressible in advance. A better question asks which bases leave a deficit even after this strengthening of the comparison.

\subsection{The expressive deficit}
Let $\operatorname{Up}(P)$ be the lattice of up-sets under inclusion. For $F\in\F$ set
\[
           J(F)=\{p\in P:F\subseteq p\},\qquad
           I(S)=\bigcap_{p\in S}p.
\]
These are antitone, and $F\subseteq I(S)$ exactly when $S\subseteq J(F)$. By~\eqref{e:mi}, $IJ=\id$. An up-set is the support of a conjunction of old letters exactly when it lies in the image of $J$. In fact the support of $A$ is $J(c(A))$.

\begin{theorem}[A count of expressive possibilities]\label{t:deficit}
The number of one-letter extremal extensions in which the new letter cannot be defined by a conjunction of old letters is
\begin{equation}
                        \Delta(c)=j(P)-|\F|.
\end{equation}
It vanishes precisely for a distributive model lattice. Adjoining one name for every missing up-set by a single extremal extension produces a distributive lattice with $j(P)$ models. Every subsequent extremal addition is then definable by a conjunction.
\end{theorem}
\begin{proof}
The map $J$ is one-to-one, so the first assertion follows by subtraction. In a distributive lattice meet-primality from Theorem~\ref{t:dist} gives $JI(S)=S$ for every up-set $S$. Conversely if $J$ is onto the up-sets, it is an order anti-isomorphism since $I$ is its inverse. Up-sets form a distributive lattice, as does its dual.

After the indicated addition the irreducible poset has not changed. All its up-sets occur as conjunctions by persistence of the old ones and introduction of the missing ones. The image of the new $J$ is therefore all up-sets. The same argument applies to every subsequent extremal extension since old conjunction supports persist.
\end{proof}

The operation just performed can be made much cheaper. A meet-generating family for $\operatorname{Up}(P)$ must contain every proper meet-irreducible. These are precisely the complements of principal ideals.
\begin{lemma}\label{l:upmi}
For finite $P$ the proper meet-irreducibles of $\operatorname{Up}(P)$ are
\[
                       U_p=P\setminus\downarrow p,\qquad p\in P.
\]
\end{lemma}
\begin{proof}
Complement exchanges intersections with unions. A nonempty ideal is the union of the principal ideals generated by its maximal elements. It is union-irreducible exactly when there is one such element, since any union containing that element contains its entire ideal in one factor.
\end{proof}

\begin{theorem}[Minimum number of new predicates]\label{t:minimum}
The minimum number of letters in an extremal extension with distributive model lattice is
\begin{equation}\label{e:minimum}
        \rho(c)=|\{p\in P: U_p\notin J(\F)\}|.
\end{equation}
At the minimum their supports are uniquely specified up to permutation. In particular $\rho(c)\le |P|$, even when $\Delta(c)$ is exponential in $|P|$.
\end{theorem}
\begin{proof}
In a distributive result each $U_p$ is the support of a conjunction. By irreducibility it must be the support of an individual letter in the conjunction. If it is absent from $J(\F)$ this letter is new. Conversely give precisely the missing $U_p$ new letters. Every up-set is an intersection of the $U_p$, so all are now expressible. This also proves uniqueness at equality.
\end{proof}
There is a direct way to test the lattice step of this argument using only columns. Work in the order dual of the model lattice, represented by the family of conjunction supports under inclusion. Both $\uparrow p$ and $\uparrow p\setminus\{p\}$ belong to it. The former is $J(p)$ and the latter is $J(p^+)$, where $p^+$ is the unique cover. The same holds in an extremal extension using the lifted irreducibles. If $U,V$ are supports and $p$ belongs to their join but to neither support, distributivity gives
\[
 (\uparrow p)\cap(U\vee V)
 =((\uparrow p)\cap U)\vee((\uparrow p)\cap V)
 \subseteq (\uparrow p)\setminus\{p\}.
\]
The left side contains $p$, a contradiction. Thus joins of supports are unions. Since the empty support also occurs, finite unions of principal up-sets give every up-set. This test identifies the exact role of irreducibility in passing between the column description and the model lattice.

For the lattice with $m\ge3$ incomparable atoms, bottom and top, $P$ is the antichain of $m$ atoms. Conjunctions give precisely the full set, the singletons and the empty set. Therefore
\[
                \Delta(c)=2^m-m-2,\qquad \rho(c)=m .
\]
One can have many missing concepts and a short list of concepts sufficient to produce them. This disparity is a reason to ask a machine for a generating family of definitions before asking it for further examples of useful definitions.

\reading{Three degrees of freedom on an antichain of three tests. The shaded pairs are exactly the supports that must be named to reach all conjunctions.}{
\node[point](all) at (0,4.0){$123$};\node[point](e) at (0,0){$\blank$};
\foreach \x/\s in {-3/12,0/13,3/23}{\node[test](b\s) at (\x,2.65){$\s$};\draw[ink](all)--(b\s);}
\foreach \x/\s in {-3/1,0/2,3/3}{\node[point](s\s) at (\x,1.3){$\s$};\draw[ink](e)--(s\s);}
\foreach \p/\i in {12/1,12/2,13/1,13/3,23/2,23/3}{\draw[ink](b\p)--(s\i);}
}

\subsection{Understanding and the cost of a definition}
To say a predicate is definable gives no estimate on the size of its shortest definition. When $S=J(F)$ is expressible the minimum conjunction size is $g(F)$. Indeed $J(c(A))=J(F)$ implies $c(A)=F$. Equivalently $A$ must cover the tests outside $S$ by the complements of its letter supports and cover none inside $S$. Thus the problem is a finite covering problem with explicitly constrained choices.

\begin{proposition}[A cost formula]\label{p:cost}
Let $w_x\ge0$ be costs for the old letters. For any up-set $S$ the least total cost of defining it by an old conjunction is the optimum of
\begin{align}
 \text{minimize}\quad &\sum_{x\in V}w_x z_x\\
 \text{subject to}\quad &z_x\in\{0,1\},\qquad z_x=0\ \text{if }S\not\subseteq S_x,\nonumber\\
 &\sum_{x:\,p\notin S_x}z_x\ge1\qquad(p\notin S).\nonumber
\end{align}
Here $S_x$ is the support of the letter $x$. Take the value $+\infty$ when infeasible. If $y_p\ge0$ for $p\notin S$ satisfy
\[
                \sum_{p\notin S_x}y_p\le w_x
                          \quad\text{whenever } S\subseteq S_x,
\]
then $\sum_{p\notin S}y_p$ is a lower bound.
\end{proposition}
\begin{proof}
A selected letter cannot exclude any test in $S$, and every test outside must be excluded at least once. This is equivalent to equality of the intersection with $S$. Multiply the covering inequalities by $y_p$, sum and exchange the two finite summations. The last constraint gives the bound.
\end{proof}
For the Boolean example the complements of individual supports are singletons. Taking $y_p=1$ outside the target for unit costs proves the exact minimum $|P\setminus S|$. A new word for a large conjunction changes the cost from that number to one if a new primitive also costs one. The choice of cost represents an audience that already knows the new word. For a beginner one may have to pay for the definition as well.

\subsection{Agency as responsibility for a comparison}
These numbers are measures of the relative expressive consequences of a decision. They are silent about the aesthetic or historical significance of the decision. If an investigator finds the $m$ missing supports in the antichain example, three different claims can be made. The definitions work, the list is minimal, and the new language might make a separate problem intelligible. The first two have proofs above. The third requires specifying the problem and showing the promised explanation.

An artificial investigator can be evaluated by asking it to state the comparison under which its proposed concept is new. If the comparison is too weak, a critic supplies a translation expressing it already. If the comparison is too strong, the investigator may show that expression in the old language has prohibitive cost. A productive disagreement of this kind generates a precise new question. The resulting agency consists partly in taking responsibility for a criterion which another investigator is free to challenge.

\section{A research programme for generative mathematics}\label{s:programme}
\subsection{Criteria for a new foundation}
A finitely axiomatized fragment can be given many different bases. Even the discovery of a universally useful operation on bases would leave open whether one has found a new foundation. A change of foundations should affect what counts as a construction, how constructions can be compared, or which proofs can be transported. It should also carry an account of the earlier practice it purports to subsume.

There is a useful intermediate goal. Given a family of languages and an operation on their models, determine the largest class of translations through which the operation passes. On such a class the result can be used independently of the language in which it was found. We pursue this for the completion of Section~\ref{s:agency}. The calculation has a positive part, a boundary and a small counterexample. Together these supply a model for the first stage of a research programme.

\subsection{First stage. A language for generation}
Write $L=\F$ as a finite lattice and $P_L$ for its proper meet-irreducibles. Put
\begin{equation}
       \widehat L=\operatorname{Idl}(P_L),\qquad
       \eta_L(x)=\{p\in P_L:x\not\le p\}.
\end{equation}
Here an ideal means a downward-closed subset, possibly empty, with no directedness requirement. The order is inclusion. We use ideals to keep $\eta_L$ covariant. By Lemma~\ref{l:mi} the map is an order embedding. It sends the bottom to the empty set, the top to $P_L$ and joins to unions. Its relation to meets records a defect:
\begin{equation}\label{e:meet-defect}
       B(x,y)=\big(\eta_L(x)\cap\eta_L(y)\big)
                         \setminus\eta_L(x\wedge y).
\end{equation}
Each element $p$ of this difference is a failure of meet-primality, with witnesses $x,y$. The proof of Theorem~\ref{t:dist} turns the triple $(x,y,p)$ into a separating experiment.

A subtlety deserves attention. Taking complements in $P_L$ turns the supports of Section~\ref{s:agency} into ideals. In the extremal extension with all supports available, the \emph{least lift} of $F$ corresponds to $\eta_L(F)$. The inclusion into the new model lattice preserves joins, and a missing meet is recovered by recording a different lift of the old meet. We can make this precise.

\begin{proposition}[The full extension as a lattice]\label{p:full}
Suppose $d$ is an extremal extension of $c$ and every up-set of $P$ occurs as a conjunction support in $d$. Then there is an order isomorphism
\[
              \Fix d\longrightarrow\widehat L,\qquad
              D\longmapsto\{p:D\not\subseteq m_p\}.
\]
It carries $s_d(F)$ to $\eta_L(F)$. The projection $D\mapsto D\cap V$ corresponds to the right adjoint of $\eta_L$.
\end{proposition}
\begin{proof}
The irreducibles of $\Fix d$ are $m_p$. Separation gives injectivity and the hypothesis gives surjectivity by complementation. The equivalence $d(F)\subseteq m_p$ if and only if $F\subseteq p$ identifies the least lift. Finally
\[
                  d(F)\subseteq D\quad\Longleftrightarrow\quad
                  F\subseteq D\cap V
\]
for every closed $D$, giving the adjunction.
\end{proof}

\subsection{An exact universal property}
In $\widehat L$ the principal ideals are the join-irreducible nonempty elements. Any join-preserving map out of it is determined by their images. This gives a universal property involving the irreducible tests rather than all points of $L$.

\begin{theorem}[Free finite joins on the tests]\label{t:univ}
For every join-semilattice $B$ with zero, restriction to the principal ideals gives a natural bijection
\[
 \Hom_{\vee,0}(\widehat L,B)\simeq
                    \Hom_{\rm ord}(P_L,B).
\]
Under this bijection a monotone map $a:P_L\to B$ produces
\begin{equation}
                    A(I)=\bigvee_{p\in I}a(p).
\end{equation}
It extends a prescribed $f:L\to B$ along $\eta_L$ exactly when
\begin{equation}\label{e:extension}
                  f(x)=\bigvee_{p:\,x\not\le p}a(p)
                       \qquad(x\in L).
\end{equation}
\end{theorem}
\begin{proof}
The formula sends unions to joins and the empty set to zero. By monotonicity the join over $\downarrow p$ equals $a(p)$. Conversely a downward-closed set is the union of the principal ideals of its members, which forces the formula. Postcomposition by a map preserving joins and zero commutes with the construction. Evaluating at $\eta_L(x)$ gives the last assertion.
\end{proof}
A frequent mistake about such a completion would be to claim it is free on the lattice $L$ with all its operations preserved. In a nondistributive example the map $\eta_L$ does not even preserve all meets. The next test gives the actual obstruction to extending a map that does preserve joins.

\begin{theorem}[An extension test]\label{t:extend}
Suppose $B$ is a finite lattice and $f:L\to B$ preserves joins and zero. Define
\begin{equation}
             a_f(p)=\bigwedge_{x:\,x\not\le p} f(x).
\end{equation}
Then $a_f$ is increasing. A join-preserving extension with zero exists precisely if
\begin{equation}\label{e:maxextend}
                f(x)=\bigvee_{p:\,x\not\le p}a_f(p)
                         \quad\text{for every }x.
\end{equation}
When it exists, $A_f(I)=\bigvee_{p\in I}a_f(p)$ is the greatest such extension.
\end{theorem}
\begin{proof}
For $p\le q$, the elements not below $q$ form a subfamily of those not below $p$, proving monotonicity. If $a$ satisfies~\eqref{e:extension}, then $a(p)\le f(x)$ for each $x\not\le p$. Thus $a\le a_f$. The right side of~\eqref{e:maxextend} is at most $f(x)$ by its definition, and dominates the right side for any solution. Existence forces equality. Theorem~\ref{t:univ} gives sufficiency and pointwise maximality.
\end{proof}

\begin{example}[The identity may have no extension]
Take the lattice with three atoms $u,v,w$ and no other proper nonzero elements. For $f=\id$ the meet defining $a_f(u)$ includes $v$ and $w$, hence is zero. The same is true at the other two atoms. The right side of~\eqref{e:maxextend} is identically zero. In particular the right adjoint of $\eta_L$ is not a join-preserving retraction.
\end{example}

\begin{corollary}\label{c:retract}
A finite lattice admits a join-preserving retraction with zero from $\widehat L$ along $\eta_L$ if and only if it is distributive.
\end{corollary}
\begin{proof}
For distributive $L$ the embedding is an isomorphism. Conversely let $r$ be the proposed retraction and suppose $x\le y\vee z$. In the ideal lattice,
\begin{equation}
 \eta x=(\eta x\cap\eta y)\cup(\eta x\cap\eta z).
\end{equation}
Applying $r$ and using monotonicity gives $x\le(x\wedge y)\vee(x\wedge z)$. Apply this inequality with $x$ replaced by $w\wedge(y\vee z)$ to get distribution of meet over join, the reverse inequality being automatic.
\end{proof}
This criterion locates a loss which an isomorphism count would overlook. The completion always projects back on models, yet this return trip respects the production of joins only under a precise law.

\subsection{Translations that lift canonically}
For a map $f:L\to M$ preserving zero and joins define
\[
             f^\ast(q)=\bigvee\{x:f(x)\le q\}.
\]
Then $f(x)\le q$ if and only if $x\le f^\ast(q)$. Suppose $f$ also preserves the top and $f^\ast(P_M)\subseteq P_L$. In this case set
\[
           \widehat f(I)=(f^\ast|_{P_M})^{-1}(I).
\]
\begin{theorem}[Functoriality on a specified class]\label{t:functor}
These maps $f$ contain identities and are closed under composition. The operation $L\mapsto\widehat L$ on this category takes values in finite distributive lattices with bounded lattice homomorphisms. The squares
\[
\begin{tikzcd}[column sep=large,row sep=large]
 L\arrow[r,"f"]\arrow[d,"\eta_L"']& M\arrow[d,"\eta_M"]\\
 \widehat L\arrow[r,"\widehat f"']&\widehat M
\end{tikzcd}
\]
commute. Conversely, a bounded lattice homomorphism $A:\widehat L\to\widehat M$ making the square commute forces $f^\ast(P_M)\subseteq P_L$ and equals $\widehat f$.
\end{theorem}
\begin{proof}
Right adjoints compose in the opposite order by successive application of the defining equivalence. Inverse images preserve unions, intersections and both bounds. For $q\in P_M$,
\[
 q\in\widehat f(\eta_L(x))
 \ \Longleftrightarrow\ x\not\le f^\ast(q)
 \ \Longleftrightarrow\ f(x)\not\le q,
\]
which gives commutativity.

For the converse, evaluate $A$ at membership of a fixed $q$. This gives a bounded lattice map $b:\operatorname{Idl}(P_L)\to\{0,1\}$. The intersection of the ideals with value one has value one and is nonempty. Write it as a union of principal ideals. Some principal ideal must have value one, hence by minimality the intersection itself is $\downarrow p$ for a unique $p$. Thus $b(I)=1$ precisely for $p\in I$. If the domain poset is empty then a bounded map to two elements cannot exist, so that case is vacuous. Commutativity now says $x\le p$ exactly when $f(x)\le q$ for every $x$. Consequently $p=f^\ast(q)$. This determines every coordinate of $A$.
\end{proof}

\begin{example}[A refused lift]
Let $L$ be the Boolean lattice of subsets of $\{1,2\}$ and $M=\{0<1\}$. Send every nonempty set to $1$. This preserves joins and both bounds. The unique proper irreducible of $M$ has inverse under the right adjoint equal to $\blank$, which is reducible in $L$. Since the two completions are already isomorphic to their respective lattices, a bounded lattice lift would force the images of the two atoms to have meet zero. Their meet is one.
\end{example}

The first stage of the programme now has a concrete output. It specifies the category, the completion, the class of arrows for which natural comparison is possible and a small witness against enlarging that class without weakening the desired comparison. This pattern is a plausible requirement on attempts to connect higher categories, type theory and geometric deformation. The simple poset proof supplies no automatic lift to those settings.

\subsection{Second stage. A system for proposing changes}
The next stage would search for operations of the preceding kind. Here is a research problem a finite system could have proposed. Starting with an arbitrary $f$, one may compute $f^\ast(q)$ and test it for irreducibility. When it fails, should one introduce a new letter, restrict the target tests or make the comparison multivalued?

There is an exact answer to the last option for maps preserving unions only. For a finite poset $Q$ let $R_q$ be a subset of $P$ for each $q\in Q$. Write
\[
              \Phi_R(I)=\{q:I\cap R_q\ne\blank\}.
\]
Replacing $R_q$ by its upward closure does not change the test, since $I$ is downward closed. Require those up-sets to satisfy $R_{q'}\supseteq R_q$ whenever $q'\le q$.
\begin{proposition}[Relational comparison]\label{p:relation}
Every union-preserving map with zero between finite ideal lattices has this form for a unique such family of up-sets. It preserves the top when every $R_q$ is nonempty. Under this latter assumption it preserves binary meets precisely when every $R_q$ is principal.
\end{proposition}
\begin{proof}
Define $R_q=\{p:q\in\Phi(\downarrow p)\}$. This is upward closed and has the specified dependence on $q$. Decomposing $I$ into principal ideals proves the representation. Conversely $\downarrow p$ meets an up-set exactly when $p$ belongs to it, proving uniqueness. Top preservation follows from nonemptiness. A principal up-set tests membership of its least element and hence respects intersections. If two different minimal elements occur, their principal lower sets both pass but the intersection misses $R_q$. Finite nonempty up-sets with only one minimal element are principal.
\end{proof}
In particular, to compare $L$ and $M$ define
\[
             R_q=\{p\in P_L:f^\ast(q)\le p\}.
\]
It is an up-set with the required contravariance. The relation gives
\[
 q\in\Phi_R(\eta_L(x))
  \Longleftrightarrow \exists p\ge f^\ast(q),\ x\not\le p
  \Longleftrightarrow f(x)\not\le q
\]
by separation by irreducibles. When $f$ preserves top, $f^\ast(q)$ is proper, so the up-set is nonempty. Thus relaxing the required comparison to preservation of unions repairs existence, at the expense of meet preservation. This calculation illustrates the feedback sought in the second stage. A failed theorem led to a larger class of comparisons and a replacement theorem.

\subsection{Third stage. A system proposing its own foundations}
If the proposed change concerns the deductive rules used in these arguments, there are at least two distinct obligations. For an extension $T'$ of a formal theory $T$ and a fragment $\Gamma$, one may ask for
\begin{equation}
           T'\vdash\varphi\quad\Longrightarrow\quad T\vdash\varphi
                                      \qquad(\varphi\in\Gamma).
\end{equation}
One may also ask that a named metatheory $B$ prove
\begin{equation}
                    B\vdash \operatorname{Con}(T)
                               \longrightarrow\operatorname{Con}(T').
\end{equation}
The former is a fragmentwise conservation assertion. The latter needs encodings of proof and contradiction and an external argument about their relation. For sufficiently strong consistent effectively axiomatized theories, the second incompleteness theorem constrains claims using a theory's own standard consistency sentence \cite{goedel}. Neither a successful finite test nor the internal adoption of an axiom labelled soundness performs the work of the second display.

\begin{problem}[Transport of a proposal]
Given a class of changes of inference rules with specified translations on proofs, determine conditions under which a construction invariant under translations of statements lifts to proof objects. Is the obstruction already visible in the automorphisms of minimal derivations?
\end{problem}
There is a small reason for the qualification about automorphisms. Take $a\imp b$, $a\imp c$, $b\imp d$, $c\imp d$. The transposition of $b,c$ fixes the question $a\imp d$ and exchanges its two shortest linear derivations. Neither can be selected equivariantly. The set of both is invariant. If a machine proposes choosing a proof as part of its new foundation, the difference between a proof and a space of proofs is therefore present before the first infinite object appears.

\section{The space of possibilities and the production of unity}\label{s:possibility}
\subsection{A question about unification}
A unification is often recognized by looking backwards. Several previously distinct proofs become instances of a single argument once an appropriate category has been found. A prospective theory of unification faces a more demanding question. Given separated fragments and some common observations, which further objects must be introduced to make a single comparison possible? Is the answer unique? Does it retain the different ways in which the fragments can disagree?

The elementary object in the following experiment is a finite family of questions with yes or no answers. We assume the complete list of admissible answer patterns has been supplied and ask for the language of conjunctions that can represent them. The choice of question determines a matrix. The choice of a new concept can amount to adding a column. We will distinguish columns generated by the old questions, columns forced by an intended law of combination and columns constituting independent measurements.

\subsection{Recovering a common language from tests}
Let $P$ be an abstract finite poset of tests. A vocabulary is a family $S=(S_x)_{x\in V}$ of up-sets. Regard $p\in S_x$ as saying $x$ is true at experiment $p$. Define
\begin{equation}
  C_S(A)=\left\{x:\bigcap_{a\in A} S_a\subseteq S_x\right\},
      \qquad m_p=\{x:p\in S_x\}.
\end{equation}
This is the usual incidence construction from formal concept analysis \cite{fca}. Its model family is the intersection closure of the rows $m_p$. An experiment may occur redundantly, even when all rows are distinct.
\begin{lemma}[Recovery of the tests]\label{l:recover}
The map $p\mapsto m_p$ identifies $P$ with the proper meet-irreducibles of $\Fix C_S$ if and only if
\begin{enumerate}
\item $p\not\le q$ implies $p\in S_x$ and $q\notin S_x$ for some $x$;
\item for each $p$ there is an $x$ with $p\notin S_x$ and $q\in S_x$ for all $q>p$.
\end{enumerate}
\end{lemma}
\begin{proof}
The first condition is precisely order reflection, since monotonicity is automatic. Under it all rows strictly above $m_p$ are indexed by $q>p$. A strict closed superset of $m_p$ is an intersection of such rows, possibly the empty intersection. A witness to (2) belongs to every strict superset and misses $m_p$, proving proper irreducibility. Conversely choose $x\in m_p^+\setminus m_p$ using Lemma~\ref{l:mi}. This proves (2). All irreducibles must occur as rows by finite generation.
\end{proof}

One may therefore start with a bare order and construct a sufficient vocabulary without presupposing any old lattice. Introduce the columns $P\setminus\downarrow p$ for every $p$. To separate $u\not\le v$ use the column indexed by $v$. To witness the second condition use the column indexed by $p$ itself. The result realizes all up-sets by conjunctions, and its lattice is $\widehat L$ whenever $P=P_L$.

\subsection{Two fragments and a common set of tests}
Let $S,T$ be two such vocabularies indexed by disjoint sets $V,W$. Write
\[
 \mathcal U_S=\left\{\bigcap_{x\in A}S_x:A\subseteq V\right\},
 \qquad \mathcal U_T=\left\{\bigcap_{y\in B}T_y:B\subseteq W\right\}.
\]
The result of allowing both vocabularies is
\begin{equation}\label{e:unity}
             \mathcal U_{S,T}
              =\{U\cap Z:U\in\mathcal U_S,\ Z\in\mathcal U_T\}.
\end{equation}
The formula includes each of the two original families because each contains $P$. It is closed under intersections. It is the least intersection-closed family containing them both.

\begin{theorem}[Complementary vocabularies]\label{t:unity}
For a finite family of vocabularies on $P$, the combined language expresses every up-set exactly when for each $p\in P$ some vocabulary contains a letter with support $P\setminus\downarrow p$. The least number of additional letters needed equals the number of missing supports of this form.
\end{theorem}
\begin{proof}
A conjunction yielding the meet-irreducible $P\setminus\downarrow p$ must include that very support by Lemma~\ref{l:upmi}. Conversely their intersections produce every up-set. Each new letter can fill only one missing support.
\end{proof}
The tests are fixed here. If the orders come from separate theories and are known only up to isomorphism, then identifying the tests is an additional mathematical choice. We treat that ambiguity next.

\subsection{Relative positions}
Suppose both test orders are isomorphic to $P$, and put $G=\Aut(P)$. Retain only the expressive families $\mathcal U_S,\mathcal U_T$, with stabilizers $G_S,G_T$ in $G$. For a choice $g\in G$ consider the ordered pair
\[
                      (\mathcal U_S,g\mathcal U_T).
\]
Call two such pairs equivalent if one automorphism of $P$ carries their respective components into one another as equal families.
\begin{proposition}\label{p:double}
The set of relative positions is in bijection with
\[
                       G_S\backslash G/G_T .
\]
In particular the minimum number of further letters required for full expressibility is constant on each double coset.
\end{proposition}
\begin{proof}
An equivalence fixes the first family and so belongs to $G_S$. The second condition is $ug\mathcal U_T=g'\mathcal U_T$, or $(g')^{-1}ug\in G_T$. This is precisely equality of double cosets. The action permutes the missing irreducible supports, giving the last assertion.
\end{proof}

Define the set $D_S=\{p:P\setminus\downarrow p\notin\mathcal U_S\}$ and similarly $D_T$. The cost of completing the union at $g$ is
\begin{equation}
                           r(g)=|D_S\cap gD_T|.
\end{equation}
For each orbit $O$ of $G$ on $P$, a uniform random $g$ sends a fixed member of $O$ uniformly through $O$, by equal stabilizer sizes. Linearity of expectation yields
\begin{equation}\label{e:mean}
        \frac1{|G|}\sum_{g\in G} r(g)
         =\sum_{O\in P/G}\frac{|D_S\cap O|\,|D_T\cap O|}{|O|}.
\end{equation}
This formula averages over identifications. Uniform weighting of double cosets is another experiment and in general gives a different result.

\begin{example}[An alignment calculation]\label{x:align}
Take an antichain $P$ of four points. Both languages contain all singleton supports, so they recover the tests by Lemma~\ref{l:recover}. Give the first language the complements of points $1,2$ and the second the complements of points $3,4$. Intersections of the singleton supports cannot produce a three-element set, so $D_S=\{3,4\}$ and $D_T=\{1,2\}$. Under a uniform permutation the image of $D_T$ is a uniform two-element set. Consequently
\[
 \Pr(r=0)=\tfrac16,\qquad
 \Pr(r=1)=\tfrac46,\qquad
 \Pr(r=2)=\tfrac16.
\]
The expectation is one as predicted. With the identity identification no further letter is needed. With the permutation interchanging the two pairs one needs two letters. Both languages have exactly the same abstract expressive power.
\end{example}

\reading{Four tests with two vocabularies. A filled cell records availability of the indicated complement. Reidentifying the tests can turn full coverage into duplication.}{
\foreach \i in {1,2,3,4}{\node[note] at (1.27*\i,2.3){$U_{\i}$};}
\foreach \y/\s in {1.6/S,.8/T,0/{gT}}{
\node[anchor=east,font=\footnotesize] at (.45,\y){$\s$};\foreach \i in {1,2,3,4}{\draw[ink!22,line width=.4pt,rounded corners=1.4pt,fill=white] (1.27*\i-.45,\y-.26)rectangle(1.27*\i+.45,\y+.26);}}
\foreach \i/\y in {1/1.6,2/1.6,3/.8,4/.8,1/0,2/0}{\filldraw[lake!55,draw=lake!85,line width=.45pt,rounded corners=1.4pt](1.27*\i-.38,\y-.19)rectangle(1.27*\i+.38,\y+.19);}
\node[note,anchor=west] at (5.7,1.6){fixed};
\node[note,anchor=west] at (5.7,.8){complementary};
\node[note,anchor=west] at (5.7,0){duplicated};
}

\subsection{The best and worst alignment}
For an $n$-element antichain put $a=|D_S|$, $b=|D_T|$. The possible values are exactly the integers in
\begin{equation}
                   \max(0,a+b-n)\le r\le \min(a,b).
\end{equation}
The bounds follow from inclusion-exclusion. To realize $r$, choose $r$ points inside $D_S$ and $b-r$ outside. A bijection from $D_T$ to that choice extends to a permutation of $P$. In particular the whole distribution is
\begin{equation}
             \Pr(r=j)=\frac{\binom aj\binom{n-a}{b-j}}{\binom nb}.
\end{equation}
This last conclusion fails for a general poset, even when the displayed bounds are compatible with the sizes of individual orbits.

\begin{example}[Correlated orbits]
Let $P$ be a disjoint union of two chains $a_i<b_i$, $i=1,2$. Its automorphism group simultaneously interchanges the two minima and the two maxima. For defect sets $\{a_1,b_1\}$ and $\{a_1,b_2\}$, the intersection size is one under either automorphism. Orbitwise unconstrained choices could instead achieve zero. As a statement about arbitrary vocabularies these defect sets are realized by giving exactly the irreducible supports outside each defect set. The example does not require either vocabulary separately to recover the order.
\end{example}
The example shows that charging a separate cost for aligning each orbit can be wrong. The group also controls which alignments can be made at the same time. This is a small example of the role of coherence in a proposed unification.

\subsection{When the identification is itself an experiment}
For $p,q\in P$, let an observation ask whether the unknown alignment sends $p$ to $q$. A positive response restricts possible alignments to a coset of the stabilizer of $p$. A list of positive responses specifies either an empty set or a coset of the pointwise stabilizer of the tested points. A proof is immediate by dividing any two solutions. The following refinement links the cost of identification to its purpose.

\begin{proposition}\label{auto:I:2}
Suppose the answers give the values of $g$ on $A\subseteq P$ and are consistent, with one solution $g_0$. Let $G_{(A)}$ be the pointwise stabilizer. The hidden deficit $gD_T$ is determined exactly when
\[
                     G_{(A)}\subseteq\operatorname{Stab}(D_T).
\]
The numerical completion cost is determined exactly when $|g_0^{-1}D_S\cap uD_T|$ is constant on $u\in G_{(A)}$.
\end{proposition}
\begin{proof}
All solutions are $g_0u$ for $u\in G_{(A)}$. Equality of the images is equivalent to $uD_T=D_T$ for each such $u$. Transport the intersection by $g_0^{-1}$ to get the second condition.
\end{proof}
In particular an observer concerned only with the number of new concepts required may stop sooner than one charged with actually constructing them. On a transitive antichain with $D_S=P$ the cost $|D_T|$ is known without data. The list $gD_T$ generally is not.

\subsection{A general form of the historical question}
The historical question can be read at three levels. First comes the architecture of mathematical universes, in which a change of space makes previously distant constructions comparable. Then comes the discovery of structures by search across a large body of formalized mathematics. A third prospect is a theory of how the very spaces in which one searches can be generated, together with tests for the cost of passing between them. These levels need not succeed one another in calendar time.

The finite calculation sharpens that prospect. Suppose each of two areas has already named every predicate that appeared useful from within it. A comparison can produce a new family of useful predicates without discovering any new fact about either area in isolation. Their value can reside in completing the common language. The proof of Theorem~\ref{t:unity} even identifies which concepts cannot be synthesized out of any number of the others by the allowed operations.

There are three reasons to resist extrapolating too quickly. An order of all decisive tests may fail to be finite or accessible. The natural operation on predicates may be a quantifier, a quotient or a limit rather than finite conjunction. Finally a valuable comparison may deliberately leave one language less expressive than another, for example to distinguish an effective proof from an existence proof. These objections suggest changes to the mathematical problem. They do not disappear by increasing the amount of computation used to solve the original one.

\subsection{The question of a law of formation for unity}
In this model the answer has two parts. The rule for combining known languages is the intersection operation~\eqref{e:unity}. The choice of how the languages refer to a common world belongs to the double coset calculation. The first has a least solution. The second may have several incomparable interpretations of equal numerical cost. A philosophy of unification that specifies only a common target leaves the second problem untouched.

One qualification will matter in Part III. A conjunction may express a condition without giving a single observation of that condition. Naming it by a binary instrument also makes its opposite available as an outcome. If an investigator keeps only separate ranges of readings on a population, this can change what the investigator can report about the population. The distinction is absent from the present problem, where we charge for positive conjunctions.

One can now state the more difficult question of autonomy. Suppose an investigator knows the order of tests but has yet to learn which extension is intended. What justifies its choice of an experiment, and how can it know when to stop? Part II begins with this problem. It then allows the investigator to challenge the adequacy of the tests themselves. The appendices establish the limits of the finite answer and record reproducible tests of the calculations of Part~I.

\appendix
\section{The full fibre for one hidden predicate}\label{a:fibre}
\subsection{Separating creation from use}
The extremal classification by itself says little about the number of possibilities below a maximal theory. We derive a formula which uses only the lattice $L=\F$. Let $H=\{h\}$. To an extension associate
\begin{equation}
 A=\{F\in L:F\in\Fix d\},\qquad
 B=\{F\in L:F\sqcup\{h\}\in\Fix d\}.
\end{equation}
In $A$ the old model is regarded literally as a subset of the larger language without $h$. Consequently $A$ describes where one may withhold $h$, and $B$ describes where one may assert it. They may overlap. Write $1$ for the top of $L$.
\begin{theorem}[Two families]\label{t:two}
Extensions correspond bijectively to pairs $(A,B)$ satisfying
\begin{align}
 &A\text{ is a down-set of }L,\qquad
 1\in B,\qquad B\text{ is meet-closed},\\
 &L\setminus A\subseteq B .
\end{align}
The ordering of theories is reverse inclusion on both coordinates. The closure on inputs without $h$ is determined by $A$. On an input $X\sqcup\{h\}$ its old part is
\begin{equation}
                b_B(c(X))=\bigwedge_{F\in B,\ c(X)\le F}F.
\end{equation}
\end{theorem}
\begin{proof}
If the lift missing $h$ exists above $F$, intersect it with any lift above $G\le F$. The result is the lift missing $h$ above $G$. This proves the down-set condition. Intersecting lifts with $h$ gives the condition on $B$. Projection gives coverage.

Conversely form the two kinds of rows from such a pair. Intersections all of whose factors have $h$ are allowed by $B$. In any other nonempty intersection the old part lies below a factor in $A$, so it belongs to $A$. The empty intersection is supplied by $1\in B$. Projection is onto, and the original pair is recovered from the rows. The least lift of $F$ has $h$ exactly when $F\notin A$. Intersecting models containing $h$ gives the final formula.
\end{proof}

For a subset $S$ of a lattice write $\langle S\rangle_\wedge$ for all its finite meets including the top. Introduce the polynomial
\begin{equation}
 Z_L(u,v)=
 \sum_{A\in\operatorname{Idl}(L)}
 u^{|A|}\!
 \sum_{\substack{B=\langle B\rangle_\wedge\\B\supseteq L\setminus A}}
 v^{|A\cap B|}.
\end{equation}
The coefficient of $u^iv^j$ counts extensions with $i$ old models where $h$ can be withheld and $j$ old models admitting both choices. The total number is $Z_L(1,1)$. An individual extension has $|L|+j$ models. Since $A$ determines all old-input observations, there are $|\operatorname{Idl}(L)|$ different experiments of this kind. Each down-set is realized by taking $B=L$.

\begin{corollary}[Stable observations and the least completion]\label{c:pair}
For a fixed $A$, the strongest theory has
\[
                 B=\langle L\setminus A\rangle_\wedge .
\]
It is extremal over $c$ exactly when $\max A\subseteq P_L$. For arbitrary $A$ the canonical maximal strengthening changes the first coordinate to
\begin{equation}
                 A^\sharp=\downarrow(A\cap P_L)
\end{equation}
and the second to $\langle P_L\setminus A\rangle_\wedge$.
\end{corollary}
\begin{proof}
The first assertion follows from the necessary inclusions. The visibility theorem identifies the condition under which the greatest theory realizing the observations is extremal. In the canonical strengthening a lift without $h$ exists above $F$ exactly when one irreducible above it has no $h$. Lifts with $h$ are intersections of the irreducible lifts with $h$, including the empty one.
\end{proof}
There is no requirement that $1$ be absent from $A$. If $1\in A$, then $A=L$, so no old input implies $h$. Nevertheless $h$ can have very strong consequences when supplied, for instance when $B=\{1\}$.

\subsection{An analytic count for chains}
Let $L$ be a chain of $m\ge1$ elements. There is a unique down-set of every size $i$. When $i<m$, every element outside $A$ is forced in $B$ and every member of $A$ is optional, since the meet of two chain elements is one of them. When $i=m$ the top must still be in $B$. Thus
\begin{align}
 Z_L(u,v)&=\sum_{i=0}^{m-1} u^i(1+v)^i
                       +u^m v(1+v)^{m-1},\\
 Z_L(1,1)&=3\cdot 2^{m-1}-1.
\end{align}
There are $m$ maximal extensions. The count of nonmaximal theories whose change to the canonical maximal theory is invisible on old inputs is
\begin{equation}
                    \sum_{i=0}^{m-1}(2^i-1)=2^m-1-m.
\end{equation}
All $2^{m-1}$ choices corresponding to $i=m$ are visibly changed. For a single old model these formulas give two theories, one visibly changed and one extremal. This is a useful test of the empty-intersection convention.

\subsection{A square calculated without search}
Let $L$ have bottom $0$, two atoms $s,t$ and top $1$. Its down-sets are
\[
 \blank,\quad \{0\},\quad\{0,s\},\quad\{0,t\},\quad
                   \{0,s,t\},\quad L.
\]
The possible sizes of the family of choices of $B$, in that order, are
\[
                           1,\quad1,\quad3,\quad3,\quad7,\quad7 .
\]
For $A=\{0\}$ the two obligatory atoms force their meet. For $A=\{0,s\}$ the other atom is obligatory and the selection of $s$ forces $0$ as well. With only the top required, all choices of the other three elements are allowed except choosing both atoms and omitting their meet. Hence the total is 22.

Among the six down-sets exactly $\{0\}$ and $L$ fail $\max A\subseteq P$. They contribute eight visibly changed theories. Four down-sets give stable observations and one maximal theory each. The remaining ten hide the change from all old-input experiments. This example will reappear in Part II, where it is the smallest base with two independent old letters and a nontrivial choice of adaptive questions.

\subsection{An exact criterion for recognition without maximality}
Given only some interventions with $h$, one observes values of $b_B$ at a set $D\subseteq L$. Fix the old-input data $A$ and a putative answer map $t:D\to L$. A proposed value $t(x)$ has to be present in $B$ and lie below every member of $B$ above $x$. Define
\begin{align}
 B_-&=\langle(L\setminus A)\cup t(D)\rangle_\wedge,\\
 B_+&=\{y\in L:\forall x\in D,\ x\le y\ \Longrightarrow\ t(x)\le y\}.
\end{align}
\begin{theorem}[Completion of partial intervention data]\label{t:partial}
A consistent extension exists precisely when $x\le t(x)$ for all $x\in D$ and $B_-\subseteq B_+$. The possible second coordinates are exactly the meet-closed families between these bounds. The extension is identifiable precisely when the bounds coincide, provided the data are consistent.
\end{theorem}
\begin{proof}
A realizing $B$ contains the range and the compulsory elements, and each of its members satisfies the implications defining $B_+$. Extensivity of the observed answers is necessary. Conversely $B_+$ contains $1$ and is meet-closed since $x\le\bigwedge_i y_i$ entails $x\le y_i$ for every $i$. For $B$ in the indicated interval, $t(x)$ belongs to $B$ and is above $x$. The upper constraint makes it the least such element. Both endpoints are thus possible, proving the uniqueness test.
\end{proof}
Failure of inclusion has a compact witness. A member $y\in B_-\setminus B_+$ is a meet of required rows and violates one observed implication. In fact at least one required row must violate it since $B_+$ is meet-closed. The witness can therefore consist of just $x$ and one forced row, with a reference to the source of that row.

\subsection{Counting the undetectable choices directly}\label{a:count}
The intervention theorem gives a second way to compute the last column of Table~\ref{tab:census} for $k=1$. For $A\in\operatorname{Idl}(L)$ write
\[
       N(A)=|\{B:B=\langle B\rangle_\wedge,\ L\setminus A\subseteq B\}|.
\]
Then the number of invisible strict strengthenings over the given base is
\begin{equation}\label{e:hidden}
           \sum_{A:\,\max A\subseteq P_L}(N(A)-1).
\end{equation}
Indeed an observation of the indicated kind has $N(A)$ possible theories, of which exactly one is its canonical maximal completion. All other $A$ give visible changes. The formula is a count of possible hidden uses of a letter under a restriction on the conditions of its introduction.

One can evaluate $N(A)$ recursively without enumerating the closures on the larger alphabet. For disjoint $D,E\subseteq L$ let $n(D,E)$ count meet-closed sets containing $1$ and $D$ and avoiding $E$. Put $K=\langle D\rangle_\wedge$. The recursion is
\begin{equation}
 n(D,E)=
 \begin{cases}
 0& K\cap E\ne\blank,\\
 1& K\cap E=\blank,\ K\cup E=L,\\
 n(K\cup\{x\},E)+n(K,E\cup\{x\})&\text{otherwise},
 \end{cases}
\end{equation}
where $x\in L\setminus(K\cup E)$ in the last line. The value is unchanged if $D$ is replaced by $K$. In the two branches one forces the presence and the absence of $x$ respectively, so the counted families partition the original ones. Both branches strictly decrease $|L\setminus(K\cup E)|$ or immediately contradict a constraint. Taking $D=L\setminus A$ and $E=\blank$ gives $N(A)$.

For fixed $A$, a single intervention at $x$ can be evaluated by replacing the unrestricted bounds by those of Theorem~\ref{t:partial}. In particular the number of possible theories after observing $t(x)=y$ with $x\le y$ is
\[
 n\big((L\setminus A)\cup\{y\},\,
                 \{z\in L:x\le z,\ y\not\le z\}\big)
\]
with zero by convention for incompatible required and forbidden sets. This gives exact counts before choosing a next experiment. Minimizing the largest count after one step need not be assumed to minimize the number of subsequent steps. Part II treats a recursive optimization explicitly.

\subsection{An interval with no independent coordinates}
Let $L$ be the square of Appendix~A and take $A=L$. Then every $B$ containing the top and closed under meets is possible. The two choices of optional rows $s,t$ are individually compatible with omission of $0$ and jointly incompatible with it. This is the smallest example of a dependence hidden by the length of a list of permissible rows.

\begin{proposition}[When all optional presences are independent]\label{p:optional}
For fixed $A$, put $K=\langle L\setminus A\rangle_\wedge$ and $O=L\setminus K$. Every subset of $O$ can be adjoined to $K$ without taking any further meets if and only if
\begin{align}
 u\in O,\ k\in K&\quad\Longrightarrow\quad u\wedge k\in K\cup\{u\},\\
 u,v\in O&\quad\Longrightarrow\quad u\wedge v\in K\cup\{u,v\}.
\end{align}
In this case $N(A)=2^{|O|}$. Otherwise $N(A)<2^{|O|}$.
\end{proposition}
\begin{proof}
Necessity follows from adjoining a singleton and a pair respectively. Conversely two members of any enlarged family are either both required, one required and one optional, or both optional. The two tests include their meet in each case. The top is already in $K$. As the possible families are distinct subsets of $O$ adjoined to $K$, failure of any test loses at least one choice.
\end{proof}
For $A=L$ these conditions say precisely that $L$ is a chain. In fact $K=\{1\}$ and the meet of two incomparable elements is a third proper element. Thus among lattices of size $m$ the chain maximizes $N(L)$, with equality only for the chain. This extremum concerns the number of possible consequences of a predicate which is never introduced from old premises.

\begin{corollary}\label{c:lifts}
For $m\ge2$ the number of theories over an $m$-element lattice satisfying $U(F)=\blank$ for every $F$ and having two lifts of exactly $r$ old models is at most
\[
                      \binom{m-1}{r-1}\quad(1\le r\le m).
\]
Every bound is attained on the chain.
\end{corollary}
\begin{proof}
Here $A=L$ and $r=|B|$. Every $B$ contains $1$, leaving a choice of $r-1$ rows among $m-1$. The chain imposes no further conditions.
\end{proof}
A measurement at all old inputs can thus be uninformative about a family of exponentially many possible responses. There is a distinction between lack of precision in a measurement and lack of an intervention in its domain. No refinement of the recording of these same answers will distinguish the choices of $B$.

\section{Infinite alphabets and the scope of the classification}\label{a:infinite}
\subsection{Why finiteness entered the proof}
The proof of Theorem~\ref{t:ext} used finiteness in two places. Every closed set had to be an intersection of irreducible ones, and an irreducible expressible as an intersection had to occur as a factor. With infinite intersections, binary irreducibility alone does not give the second property. On the complete chain $[0,1]$ every proper element is binary meet-irreducible. Each such $x$ is also the infimum of the sequence
\[
                      x+(1-x)/n,\qquad n=1,2,\ldots,
\]
none of whose entries is $x$.

Call $p$ completely meet-irreducible if any representation $p=\bigcap S$ by closed sets includes $p$ in $S$. This excludes the top. Let $P^\infty$ denote this set. Assume
\begin{equation}\label{e:spatial}
            F=\bigcap_{p\in P^\infty,\ F\subseteq p}p
                       \qquad(F\in\F).
\end{equation}
\begin{theorem}[Arbitrary intersections]\label{t:infinite}
Under~\eqref{e:spatial}, maximal conservative extensions among all closures by a set $H$ are classified by increasing maps $P^\infty\to\Pow(H)$, with all intersections allowed in the construction. The completely meet-irreducibles in each extension are the unique lifts of $P^\infty$.
\end{theorem}
\begin{proof}
For a label take all intersections of the lifted rows. Projection commutes with arbitrary intersections, using the correct top on each alphabet. The displayed assumption gives all base models. A lift of $p\in P^\infty$ has $p$ among the projected factors. Every other factor lies above the lifted row by monotonicity. This proves uniqueness. A smaller conservative family would have to keep every such lift, so cannot be smaller. Conversely for any extension the least lifts of $P^\infty$ generate a conservative subfamily. Finally a completely irreducible must be a generator, and uniqueness of the lift prevents any generator from being an intersection of strictly larger members.
\end{proof}

\begin{proposition}[Finite character supplies separation]\label{p:sep}
In classical set theory with choice, a closure of finite character on a set satisfies~\eqref{e:spatial}.
\end{proposition}
\begin{proof}
Fix $F$ closed and $x\notin F$. Order closed supersets of $F$ missing $x$ by inclusion. Each nonempty chain has an upper bound given by its union. Indeed a finite subset of the union lies in a single stage, so its closure stays in the union. The empty chain has upper bound $F$. By Zorn's lemma there is a maximal such $p$. Every strict closed superset contains $x$, whence their intersection cannot be $p$. This gives a completely meet-irreducible separating $F$ from $x$. Vary $x$ to obtain the formula.
\end{proof}
The use of choice is visible in this proof. An algorithm to enumerate the finite premises of a closure supplies no algorithm for selecting all these maximal sets.

\subsection{The price of an infinitary label}
Consider the identity closure on an infinite set $V$. Its completely irreducible sets are the complements of singletons, since any set with two missing letters is the intersection of two strict supersets. A new letter $h$ is therefore labelled by an arbitrary set $A\subseteq V$ through
\[
               h\notin\lambda(V\setminus\{a\})
                       \quad\Longleftrightarrow\quad a\in A .
\]
The corresponding closure satisfies
\begin{align}
 h\in d(X)&\quad\Longleftrightarrow\quad A\subseteq X,\\
 d(X\sqcup\{h\})\cap V&=X\cup A\qquad (X\subseteq V).
\end{align}
Indeed an old input eliminates exactly the coatoms whose omitted letter is in $X$. Adding $h$ also eliminates the coatoms indexed by $A$. Thus the extremal extension has finite character precisely when $A$ is finite. For infinite $A$ the conclusion $h$ from $A$ has no finite premise. For finite $A$ the basis $A\imp h$, $h\imp a$ for $a\in A$ proves sufficiency.

\begin{example}[A maximal finite-character theory which is not maximal absolutely]
Set $A=V$ infinite and take just the rules $h\imp a$ for every $a\in V$. The extension has finite character and is conservative. Its models are all old sets without $h$ together with the full set $V\sqcup\{h\}$. Every proper old set must still have a lift under a conservative strengthening. The only removable model is $V$ without $h$. Removing it forces $h$ from $V$ and from no finite old set. Thus the theory is maximal among extensions of finite character although its absolute maximal strengthening is strictly stronger.
\end{example}
This example distinguishes a limitation on the objects of a category from a limitation on the search for a maximal object. Unlimited computation in the finite-character category would still give a different answer to the maximality question.

\subsection{Compactness as an exact test}
Give a set of rows $P$ coordinates in $\{0,1\}^W$ by membership of letters. For a letter $x$ put
\[
        N_x=\{p\in P:x\notin m_p\}.
\]
Let $d$ be the closure generated by the rows under arbitrary intersections. Membership of $x$ in $d(A)$ is equivalent to the cover
\begin{equation}
                     N_x\subseteq\bigcup_{a\in A}N_a .
\end{equation}
\begin{proposition}\label{p:cover}
The closure has finite character exactly when every such cover has a finite subcover. In particular compactness of the row set in the product topology is sufficient.
\end{proposition}
\begin{proof}
A row containing $A$ but missing $x$ witnesses the failure of the cover. This proves the equivalence directly by the definition of finite character. In the product topology every $N_x$ is both open and closed relative to the row set. In a compact row set it is compact, so each displayed cover admits a finite subcover.
\end{proof}
Compactness of the row set is stronger than necessary. The coatoms of an infinite Boolean lattice, taken without their limit point $V$, form an infinite discrete subspace. They define the identity closure of finite character. Each omitted-letter locus is a singleton even though the union of these loci is noncompact. The exact condition is local to the desired conclusion.

\section{A finite census and its checks}\label{a:census}
\subsection{Method of enumeration}
Use letters numbered $0,\ldots,n-1$, identifying a subset with the sum of the corresponding powers of two. Thus intersection is the bitwise conjunction of the two integers. Write $t=2^n-1$. There are $2^t$ candidate families containing the full row $t$, since all $t$ proper rows can be selected independently. For each candidate $F$ the direct test is
\begin{equation}
              (\forall a,b\in F)\quad (a\mathbin{\&}b)\in F.
\end{equation}
Pairwise closure suffices on a finite set, with the empty intersection supplied separately. At $n=4$ this requires only 32,768 candidates. No classification theorem enters this generation step.

For a split into $v$ old letters and $k$ new letters use the low $v$ bits for the old language and project by conjunction with $2^v-1$. Partition the accepted families by the resulting projected family. Within each part mark a family maximal in the order on theories exactly when no strictly smaller accepted family in that part is contained in it. This computation again has no use for irreducible labels.

Independently calculate $P$ by testing binary intersections of strict supersets. Count up-sets by listing subsets of $P$ and checking the order condition. Construct the family generated by the least lifts of $P$ by starting at the full row and, for each lift $m$, adjoining all intersections of present rows with $m$. After $i$ lifts this procedure has exactly the intersections of subsets of the first $i$, by induction on $i$. Compare the result with the list of minimal families.
\begin{table}[htbp]
\centering\small
\caption{All labelled families grouped by the size of the observed alphabet. The final three columns partition the extensions.}\label{tab:census}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}rrrrrrr@{}}
\toprule
$v$&$k$&Bases&Theories&Maximal&Visible&Invisible\\
\midrule
0&1&1&2&1&1&0\\
0&2&1&7&1&6&0\\
1&1&2&7&3&3&1\\
1&2&2&61&5&47&9\\
2&1&7&61&17&23&21\\
2&2&7&2480&47&1712&721\\
3&1&61&2480&286&850&1344\\
\bottomrule
\end{tabular*}
\end{table}
For the last two columns in Table~\ref{tab:census} exclude maximal theories. A visible change is a difference between the old-input answer tables of $d$ and $d^\sharp$, including hidden outputs. An invisible change is a strict strengthening with equal answers on every old input. Testing closed old inputs suffices by~\eqref{e:section}. Under the observation that also discards hidden outputs all changes in the table would be invisible by definition.

\reading{The same 2,480 theories viewed through two vocabularies. Segment widths are proportional to counts. Maximal theories already equal their canonical strengthening. The two remaining groups distinguish detectable changes from changes missed by every old input.}{
\foreach \x/\t/\c in {0/Maximal/ink!85,3/Visible/lake!45,6/Invisible/rust!40}{
\fill[\c,rounded corners=.6pt](\x,2.8) rectangle ++(.26,.26);
\node[anchor=west,font=\footnotesize] at (\x+.34,2.93){\t};}
\foreach \y/\v/\a/\b/\c in {1.8/2/47/1712/721,.35/3/286/850/1344}{
\node[anchor=east,font=\footnotesize] at (-.12,\y+.275){$v=\v$};
\fill[ink!85](0,\y) rectangle ({.003488*\a},\y+.55);
\fill[lake!45]({.003488*\a},\y) rectangle ({.003488*(\a+\b)},\y+.55);
\fill[rust!40]({.003488*(\a+\b)},\y) rectangle (8.65,\y+.55);
\node[font=\footnotesize,text=ink] at ({.003488*(\a+.5*\b)},\y+.275){\b};
\node[font=\footnotesize,text=ink] at ({.003488*(2480-.5*\c)},\y+.275){\c};
\draw[ink!85]({.003488*.5*\a},\y)--++(0,-.2)node[below,font=\footnotesize]{\a};}
}

\subsection{A finer decomposition}
For three old letters and one new letter we record the following statistics. Let $m$ be the size of the old lattice, $p=|P|$, $j$ the number of ideals of $P$, and $b$ the number of labelled bases with the displayed statistics. Let $f$ count all extensions of one such base and $v,i$ the two counts of strict changes. Entries in these last three columns are per base. The final column marks distributivity.
\begin{table}[htbp]
\centering\small
\caption{The 61 bases on three letters, grouped by the stated statistics.}\label{tab:three}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}rrrrrrrc@{}}
\toprule
$m$&$p$&$j$&$b$&$f$&$v$&$i$&Distributive\\
\midrule
1&0&1&1&2&1&0&yes\\
2&1&2&7&5&2&1&yes\\
3&2&3&12&11&4&4&yes\\
4&2&4&9&22&8&10&yes\\
4&3&4&6&23&8&11&yes\\
5&3&5&3&43&15&23&yes\\
5&3&5&3&45&16&24&yes\\
5&3&6&6&44&14&24&no\\
5&3&8&1&47&13&26&no\\
6&3&6&6&78&28&44&yes\\
6&4&10&3&88&24&54&no\\
7&4&9&3&145&50&86&no\\
8&3&8&1&233&87&138&yes\\
\bottomrule
\end{tabular*}
\end{table}
Checks on Table~\ref{tab:three} include $f=j+v+i$ in every row, $\sum b=61$, $\sum bf=2480$, and $\sum bj=286$. The count of distributive bases is 48. The two rows with $m=5,p=3,j=5$ differ in their whole fibres even though the extremal counts agree. This is a reason to retain the poset of intermediate presentations alongside a classification of the strongest ones.

\subsection{Independent evidence and its limits}
For each base, the census enumerator records the individual counts in a machine-readable table. It tests the formula for the number of maximal extensions, the irreducible projections, uniqueness of lifts at the irreducibles and the visibility criterion. Where the split has two new letters it checks the composition criterion through the intermediate alphabet containing the first one. Distributivity is tested on triples of elements directly using intersection and closure of union.

A separate enumerator uses the two families of Appendix~A in place of an enumeration of enlarged model families. On all 61 three-letter bases it recovers the same breakdown, including the 1,344 invisible changes. These calculations are exhaustive for the listed sizes. They cannot distinguish a general theorem from a false assertion whose first counterexample has five letters. Their role is to give a second route to small cases and to make costs of observation concrete. For example the two partitions of 2,480 families with $v=2$ and $v=3$ disagree dramatically. Treating visibility as a property of the underlying theory without specifying the observable alphabet would already fail on this finite census.

\subsection{Archive of computational files}
The numerical statements of this appendix are produced by the following files of the source package. File names appear only in this table; the activities they record are described in the text.
\begin{center}
\begin{tabularx}{\textwidth}{lX}
\toprule
file & content\\
\midrule
\texttt{pilot/atlas.cjs} & counts of maximal extensions, irreducible projections and visibility\\
\texttt{pilot/atlas.json} & the individual counts for the 61 bases\\
\texttt{pilot/check-pairs.cjs} & independent check using the two families of Appendix~A\\
\bottomrule
\end{tabularx}
\end{center}

\section{Terms and abbreviations}\label{a:terms}
Table~\ref{tab:termsI} collects the terms introduced in this part and fixes the meaning each has in the text.
{\small
\begin{xltabular}{\textwidth}{@{}lX@{}}
\caption{Terms introduced in this part and their meaning.}\label{tab:termsI}\\
\toprule
Term & Meaning\\
\midrule
\endfirsthead
\toprule
Term & Meaning\\
\midrule
\endhead
\bottomrule
\endlastfoot
Conservative extension & A closure $d$ on $V\sqcup H$ whose restriction $\res_V d$ equals $c$; equivalently $d(X)\cap V=c(X)$ for every $X\subseteq V$.\\
Proper meet-irreducible models $P=P(c)$ & The proper members of $\F=\Fix c$ that are not the intersection of two strictly larger members; equivalently the proper members with a unique cover.\\
Extremal extension & A conservative extension admitting no proper conservative strengthening, that is, a maximal element of the fibre $\E_H(c)$.\\
Canonical maximal strengthening $d^\sharp$ & The extremal extension $d_{U_d|_P}$; it strengthens $d$, and its old-input answers agree with those of $d$ exactly when $U_d=U^\sharp$.\\
Envelope $U^\sharp$ & For an increasing $U:\F\to\Pow(H)$, the map $U^\sharp(F)=\bigcap_{p\in P,\ F\subseteq p}U(p)$, the empty intersection being $H$; when $d$ realizes $U$, it is the observed hidden part of $d^\sharp$.\\
Support $S_x$ & The up-set $\{p\in P:x\in p\}$ of an old letter $x$, and $S_h=\{p:h\in\lambda(p)\}$ for a new letter $h$; $A\imp b$ holds exactly when $\bigcap_{x\in A}S_x\subseteq S_b$.\\
Least lift $s_d(F)$ & The enlarged model $s_d(F)=d(F)=F\sqcup U_d(F)$, where $U_d(F)=d(F)\cap H$; it is contained in every enlarged model whose projection contains $F$.\\
Generative depth $D_r(s)$ & $\log_2|\mathcal R_r(s)|$, where $\mathcal R_r(s)=\{q(t):s\xto{\le r}t\}$ is the set of observations reachable from $s$ in at most $r$ permitted moves.\\
Expressive deficit $\Delta(c)$ & $j(P)-|\F|$, the number of one-letter extremal extensions in which the new letter is not a conjunction of old letters.\\
Free amalgam & The family $\D_1\times_\F\D_2=\{D_1\cup D_2:D_i\in\D_i,\ D_1\cap V=D_2\cap V\}$, which is the model family of the union of the two presentations and the least theory with the two given restrictions.\\
Extremal amalgam & The unique upper endpoint of the interval of theories with two given extremal restrictions; also called the maximal amalgam.\\
Visible change & A difference between the old-input answer tables of $d$ and $d^\sharp$, including hidden outputs.\\
Invisible change & A strict strengthening of $d$ with equal answers on every old input.\\
Universal generative geometry & The wider problem of finding constructions with universal properties of this kind in other settings.\\
\end{xltabular}
}

\section*{Declarations}
\subsubsection*{Authorship and the use of AI}
WiseMotif.ai is an AI-native company, and the research reported here was carried out throughout with AI assistance,
including the GAI-MUA engine for reasoning and the discovery of mathematical structure, for search and for formal
verification. The ideas, the framework and the theory originate with the author, who is
responsible for the work; it is protected by copyright.

\subsubsection*{Licence}
Readers may reuse the text under the Creative Commons Attribution 4.0 International licence (CC BY 4.0); the Lean
code of the formal companion is released under the Apache License~2.0.

\subsubsection*{Data and code}
Formal companion, code and output of the computations accompany the work; the appendices describe the files and what
they check.

\subsubsection*{Competing interests}
The author declares no competing interests.
\references
\end{document}